\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Minimax recovery and Richardson extrapolation for Stieltjes transforms}}
\title[Recovery of Stieltjes transforms]{Minimax recovery and Richardson extrapolation for Stieltjes transforms}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We determine the minimax error up to polynomial factors for extrapolating a Stieltjes transform with density between one and two times $e^{-ct^{1/d}}$ from noisy samples at $i^{-d}$. The estimates allow individual error budgets, subsets of a linearly growing grid and adaptive sampling in the lower bound. We determine the transition for high moments and the distance to positive interpolation.

For Richardson extrapolation one saddle point controls both the error and the number of coefficients recovered on arbitrary subsequences. An error equivalent on a single nested grid determines a moment asymptotic and hence the errors on other grids.
\end{abstract}
\maketitle
The minimax question permits any estimator. Richardson extrapolation fixes the estimator and varies the measure and grid. In each case interpolation at a single pole gives the kernel to be integrated against the unknown measure.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:unitI]{The optimal error under noise} & \pageref{part:unitI}\\
II. & \hyperref[part:unitII]{Extrapolation on arbitrary grids and the recovery of moments} & \pageref{part:unitII}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{The optimal error under noise}{unitI}
\definecolor{ink}{RGB}{26,69,101}
\definecolor{sea}{RGB}{24,101,91}
\definecolor{rust}{RGB}{155,58,35}
\newcommand{\dd}{\,d}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\pf}[1]{\hyperref[I:proof:#1]{p.\,\pageref*{I:proof:#1}}}
\newcommand{\markpf}[1]{\phantomsection\label{I:proof:#1}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,ink!85,semithick}}

\newcommand{\asinh}{\operatorname{arsinh}}
\newcommand{\atanh}{\operatorname{artanh}}
\newcommand{\cR}{\mathcal R}
\newcommand{\wt}{\widetilde}

\section{The noisy extrapolation problem}
How accurately do samples of a Stieltjes transform near zero determine its value at zero? For fixed $c,d>0$ the transform
\begin{equation}\label{I:model}
 f(x)=\int_0^\infty\frac{h(t)}{1+xt}\dd\mu(t),\qquad
 \dd\mu(t)=e^{-ct^{1/d}}\dd t,\qquad 1\le h\le2
\end{equation}
has derivatives of every order there, but its Taylor series has radius zero. We observe $f(i^{-d})$ with bounded additive errors. Write $\cR$ for the infimum, over all estimators, of the largest absolute error over the measurable densities in \eqref{I:model} and all allowed errors.

\begin{maintheorem}\label{I:threshold}
Let $c=2\pi$, $d=2$. Take the first $m$ indices with errors of modulus at most $e^{-\eta m}$. Put
\[
 L=4\log(1+\sqrt2),\qquad M=\operatorname{arcosh}(19+12\sqrt3).
\]
For $\eta\ge M$, including noiseless data, the error for estimating $f(0)$ satisfies
\[
                  -\log\cR=mL+O(\log m).
\]
For $0<\eta<M$ the limiting exponent is strictly smaller. The distance in the maximum norm from the true samples to real data admitting no positive Stieltjes representation is $\exp(-mM+O(\log m))$, uniformly in $h$.
\end{maintheorem}

On the exponential scale $m$ samples at the threshold recover about $5.0862m$ bits from $6.3139m$ bits per sample. At the threshold the largest amplification occurs at an index asymptotic to $m\sqrt{1+\sqrt3}/2$.

The same data determine successive derivatives at zero. On dividing the $j$th derivative by its value for $h=1$, its range is $[1,2]$. At the precision of Theorem~\ref{I:threshold} the minimax error tends to zero for $j/m\to\theta<\pi/\sqrt8$ and to $1/2$ for $\theta>\pi/\sqrt8$. Theorem~\ref{I:moments} gives the rate and the limiting profile at the transition.

Linear recovery of scalar targets on symmetric convex classes is classical \cite{fou}. Grabovsky \cite{grab} studied reconstruction and uncertainty for Stieltjes functions from approximate frequency data. The density constraint on a discrete grid occurs in extremal polynomial theory \cite{kv}. Here one potential accounts for approximation on the half-line and the residues at the negative poles.

\Needspace{12\baselineskip}

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule \textbf{Theorem}&\textbf{Result}&\textbf{Proof}\\ \midrule
\ref{I:threshold}, \ref{I:distance}&Precision threshold and loss of positivity&\pf{threshold}, \pf{distance}\\
\ref{I:main}&Optimal recovery at zero and throughout the slit plane&\pf{main}\\
\ref{I:design}&Optimal choice of indices, allowing adaptive sampling&\pf{design}\\
\ref{I:moments}, \ref{I:mdesign}&Moment recovery, the Gaussian transition and sampling&\pf{moments}, \pf{mdesign}\\
\ref{I:perturb}&Extrapolation in the presence of an analytic summand&\pf{perturb}\\
\bottomrule
\end{tabularx}
\end{center}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.1cm,y=.56cm]
\draw[ax] (0,0)--(2.15,0) node[right] {$y$};
\draw[ax] (0,0)--(0,7.05) node[above right,ink] {$H_\nu(-y^2)/\log 2$};
\draw[sea,very thick] (0,0)--(1,0);
\foreach \x/\lab in {0/0,.5/{.5},1/1,1.5/{1.5},2/2}
  \draw[ink] (\x,0)--++(0,-.13) node[below] {$\lab$};
\foreach \x in {2,4,6} \draw[ink] (0,\x)--++(-.014,0) node[left] {$\x$};
\draw[dashed,sea] (0,5.08621)--(2.08,5.08621);
\draw[rust,densely dashed] (.826446,0)--(.826446,6.31391);
\draw[ink!45,dotted] (1,0)--(1,6.2);
\draw[ink,line width=1.1pt] plot coordinates {(0.000000,0.00000) (0.001000,0.06445) (0.002000,0.11690) (0.005000,0.25260) (0.010000,0.44520) (0.020000,0.77042) (0.030000,1.05040) (0.040000,1.30105) (0.050000,1.52993) (0.060000,1.74150) (0.070000,1.93873) (0.080000,2.12373) (0.090000,2.29808) (0.100000,2.46301) (0.110000,2.61952) (0.120000,2.76841) (0.130000,2.91036) (0.140000,3.04594) (0.150000,3.17566) (0.160000,3.29993) (0.170000,3.41915) (0.180000,3.53364) (0.190000,3.64369) (0.200000,3.74958) (0.210000,3.85154) (0.220000,3.94980) (0.230000,4.04454) (0.240000,4.13595) (0.250000,4.22419) (0.260000,4.30942) (0.270000,4.39177) (0.280000,4.47137) (0.290000,4.54833) (0.300000,4.62278) (0.310000,4.69481) (0.320000,4.76452) (0.330000,4.83199) (0.340000,4.89731) (0.350000,4.96056) (0.360000,5.02180) (0.370000,5.08110) (0.380000,5.13853) (0.390000,5.19415) (0.400000,5.24801) (0.410000,5.30016) (0.420000,5.35066) (0.430000,5.39954) (0.440000,5.44686) (0.450000,5.49265) (0.460000,5.53694) (0.470000,5.57978) (0.480000,5.62120) (0.490000,5.66124) (0.500000,5.69991) (0.510000,5.73724) (0.520000,5.77327) (0.530000,5.80802) (0.540000,5.84151) (0.550000,5.87375) (0.560000,5.90478) (0.570000,5.93461) (0.580000,5.96325) (0.590000,5.99071) (0.600000,6.01702) (0.610000,6.04219) (0.620000,6.06622) (0.630000,6.08913) (0.640000,6.11093) (0.650000,6.13162) (0.660000,6.15120) (0.670000,6.16969) (0.680000,6.18708) (0.690000,6.20338) (0.700000,6.21859) (0.710000,6.23271) (0.720000,6.24572) (0.730000,6.25764) (0.740000,6.26846) (0.750000,6.27815) (0.760000,6.28672) (0.770000,6.29416) (0.780000,6.30044) (0.790000,6.30555) (0.800000,6.30947) (0.810000,6.31218) (0.820000,6.31364) (0.830000,6.31383) (0.840000,6.31270) (0.850000,6.31021) (0.860000,6.30632) (0.870000,6.30095) (0.880000,6.29404) (0.890000,6.28550) (0.900000,6.27524) (0.910000,6.26312) (0.920000,6.24899) (0.930000,6.23266) (0.940000,6.21388) (0.950000,6.19230) (0.960000,6.16744) (0.970000,6.13857) (0.980000,6.10443) (0.990000,6.06239) (0.995000,6.03624) (0.999000,6.00958) (0.999999,6.00002) (1.000000,6.00000) (1.000001,5.99998) (1.001000,5.99042) (1.005000,5.96367) (1.010000,5.93726) (1.020000,5.89419) (1.030000,5.85833) (1.040000,5.82704) (1.050000,5.79908) (1.060000,5.77370) (1.070000,5.75042) (1.080000,5.72890) (1.090000,5.70888) (1.100000,5.69018) (1.110000,5.67261) (1.120000,5.65608) (1.130000,5.64045) (1.140000,5.62566) (1.150000,5.61161) (1.160000,5.59825) (1.170000,5.58553) (1.180000,5.57338) (1.190000,5.56177) (1.200000,5.55066) (1.210000,5.54001) (1.220000,5.52979) (1.230000,5.51998) (1.240000,5.51055) (1.250000,5.50148) (1.260000,5.49273) (1.270000,5.48431) (1.280000,5.47618) (1.290000,5.46834) (1.300000,5.46076) (1.310000,5.45344) (1.320000,5.44636) (1.330000,5.43950) (1.340000,5.43287) (1.350000,5.42644) (1.360000,5.42020) (1.370000,5.41416) (1.380000,5.40830) (1.390000,5.40261) (1.400000,5.39708) (1.410000,5.39171) (1.420000,5.38649) (1.430000,5.38142) (1.440000,5.37649) (1.450000,5.37169) (1.460000,5.36702) (1.470000,5.36247) (1.480000,5.35804) (1.490000,5.35372) (1.500000,5.34952) (1.510000,5.34542) (1.520000,5.34142) (1.530000,5.33752) (1.540000,5.33372) (1.550000,5.33000) (1.560000,5.32638) (1.570000,5.32284) (1.580000,5.31938) (1.590000,5.31601) (1.600000,5.31271) (1.610000,5.30949) (1.620000,5.30634) (1.630000,5.30326) (1.640000,5.30024) (1.650000,5.29730) (1.660000,5.29441) (1.670000,5.29159) (1.680000,5.28883) (1.690000,5.28613) (1.700000,5.28348) (1.710000,5.28089) (1.720000,5.27835) (1.730000,5.27586) (1.740000,5.27343) (1.750000,5.27104) (1.760000,5.26870) (1.770000,5.26640) (1.780000,5.26415) (1.790000,5.26195) (1.800000,5.25979) (1.810000,5.25767) (1.820000,5.25558) (1.830000,5.25354) (1.840000,5.25154) (1.850000,5.24957) (1.860000,5.24764) (1.870000,5.24575) (1.880000,5.24389) (1.890000,5.24206) (1.900000,5.24027) (1.910000,5.23850) (1.920000,5.23677) (1.930000,5.23507) (1.940000,5.23340) (1.950000,5.23176) (1.960000,5.23014) (1.970000,5.22856) (1.980000,5.22700) (1.990000,5.22547) (2.000000,5.22396) (2.010000,5.22248) (2.020000,5.22102) (2.030000,5.21959) (2.040000,5.21817) (2.050000,5.21679) (2.060000,5.21542) (2.070000,5.21408) (2.080000,5.21276)};
\fill[rust] (.826446,6.31391) circle(2.1pt);
\draw[rust,<-] (.84,6.4)--(1.06,7.25) node[right] {$6.3139\ldots$ bits per sample};
\node[sea,below left] at (2.08,5.08){$5.0862\ldots$ bits at infinity};
\node[rust,anchor=east] at (.81,2.15){$y_*=\tfrac12\sqrt{1+\sqrt3}$};
\draw[sea,thin] (.01,-.84)--(.01,-1.03)--(.99,-1.03)--(.99,-.84);
\node[below,sea] at (.5,-1.03){sampled interval};
\end{tikzpicture}
\caption{The noiseless rate for the first $m$ indices with $c=2\pi$, $d=2$. At positive $y$ the height gives the limiting exponent in bits for an unsampled index divided by $m$ approaching $y$ at polynomial separation from the grid. Its maximum fixes the precision needed to retain the rate at infinity.}\label{I:f:rate}
\end{figure}

\subsection{Computing the rate}
Fix $B\ge1$ and take any $I\subset\{1,\ldots,\lfloor Bm\rfloor\}$. At $i\in I$ allow an error of modulus at most $e^{-m\eta_i}$, $\eta_i\ge0$. On $[(i-1)/m,i/m]$ give $\nu$ density one and set $\eta(y)=\eta_i$ there. Ignore shared endpoints and set $\nu=0$ off these cells.

For any $0\le\tau\le\nu$ of mass $\alpha$, push $\tau$ forward by $y\mapsto-y^d$ to get $\wt\tau$. The corresponding measure $\rho$ on the positive axis must have mass $\alpha$. Define
\begin{align}
 p&=2/d,\qquad k=c/\mathrm B(p/2,1/2),\notag\\
 h_\tau(r)&=kr^p+\int\left(1-\frac{y^{d/2}}{\sqrt{y^d+r^2}}\right)\dd\tau(y),
 \qquad h_\tau(b)=\alpha .\label{I:mix}
\end{align}
Here $\mathrm B$ is the beta function. Mix the arcsine probability laws on $[0,r^2]$ against $\dd h_\tau(r)$ for $0<r<b$ to obtain $\rho$. Write
\begin{equation}\label{I:pot}
 U(z)=\int\log|z-v|\dd(\rho-\wt\tau)(v),\quad
 F_\tau=-U(0),\qquad H_\tau(z)=F_\tau+U(z).
\end{equation}
Then $H_\tau(\infty)=F_\tau$. For $\tau=0$ put $b=0$ and all potentials zero.

\begin{maintheorem}\label{I:main}
There is a unique $0\le\tau\le\nu$ satisfying
\begin{equation}\label{I:choice}
 H_\tau(-y^d)\le\eta(y)\quad\tau\text{-a.e.},\qquad
 H_\tau(-y^d)\ge\eta(y)\quad(\nu-\tau)\text{-a.e.}
\end{equation}
For the following formula assume $d\ge2$ or all precisions $\eta_i$ bounded below by a fixed positive number. For the target $f(0)$,
\begin{equation}\label{I:rate}
                 -\log\cR=m F_\tau+O(\log(2m)).
\end{equation}
For $f(-1/(m^d z))$, replace $F_\tau$ by $H_\tau(z)$. This holds uniformly on compact subsets of $\CC\setminus[0,\infty)$ at distance at least $m^{-A}$ from the sampled poles $-(i/m)^d$, for fixed $A>0$. The constants are uniform in the index set and stated precision range. One choice of poles and numerator zeros works for every target. The discrete version below allows arbitrary precisions for every $d$.
\end{maintheorem}

\begin{maintheorem}\label{I:design}
For a common precision $\eta>0$, allow $m$ samples from the first $\lfloor Bm\rfloor$ indices. The optimum even for adaptive sampling satisfies
\begin{equation}\label{I:opt}
 -\log\cR_{\rm opt}=m\max\left\{F_\tau:
 \ 0\le\dd\tau\le\dd y,\quad
 \|\tau\|\le1,\quad \sup_{y\ge0}H_\tau(-y^d)\le\eta\right\}+O(\log(2m)).
\end{equation}
The measures are on $[0,B]$ and $\|\tau\|$ denotes mass. Rounding quantiles of a maximizer gives a sampling rule. Without noise the unique maximizing measure is Lebesgue measure on $[B-1,B]$.
\end{maintheorem}

\section{The two measures}
The conditions on the positive measure are
\begin{equation}\label{I:contact}
 H_\tau(v)\le c v^{1/d}\quad(v\ge0),\qquad
 H_\tau(v)=c v^{1/d}\quad(0\le v\le b^2).
\end{equation}
We use this equality twice, with zeros for the upper error bound and interpolation nodes for the lower bound.

\begin{lemma}\label{I:compute}
Equation \eqref{I:contact} holds, and
\begin{align}
 F_\tau&=\inf_{a>0}\left\{\frac{2k}{p}a^p+
             2\int\asinh(y^{d/2}/a)\dd\tau(y)\right\},\label{I:mass}\\
 H_\tau(-x^2)&=2\int_0^b\asinh(x/r)\dd h_\tau(r)
                    -\int\log|1-x^2/y^d|\dd\tau(y)\qquad(x>0).\label{I:noise}
\end{align}
For $\alpha>0$ the minimum is at $b$ and the maximum of $H_\tau$ on the negative axis is attained on $\supp\wt\tau$.
\end{lemma}
\begin{proof}
The arcsine law in \eqref{I:mix} is the law of $r^2\cos^2\theta$ for uniform $\theta$ on $[0,\pi]$. Its potential at $x^2$, $x\ge0$, is $2\log(r/2)$ plus $2\operatorname{arcosh}(x/r)$ if $x>r$, with only the constant inside. At $-x^2$ the added term is $2\asinh(x/r)$. These formulas follow by averaging $\log|z-r\cos\theta|$ using the two roots of $w^2-2zw/r+1=0$. This gives \eqref{I:noise}. Half the derivative in $x$ of the positive potential at $x^2$ is
\[
 \int_0^{\min(x,b)}\frac{h_\tau'(r)}{\sqrt{x^2-r^2}}\dd r .
\]
Extending the integral to $x$ gives $cp x^{p-1}/2+\int x/(x^2+y^d)\dd\tau(y)$ by $r=x\sin\theta$. One may integrate first in $x$ by Tonelli. Subtraction proves \eqref{I:contact}. Integrating $2\log(r/2)$ by parts in \eqref{I:mix} gives \eqref{I:mass}, since the derivative of the expression there is $2(h_\tau(a)-\alpha)/a$.
On a gap in the negative support the derivative of $H_\tau(-s)$ in $\log s$ is
\[
 \int\frac{s}{s+v}\dd\rho(v)-\int\frac{s}{s-y^d}\dd\tau(y).
\]
It is strictly increasing in each gap, positive before the first point and negative beyond the last.
\end{proof}

\begin{lemma}\label{I:regular}
For some $\delta>0$ and $C$ depending only on $B,c,d$, both $\rho$ and $\wt\tau$ give mass at most $Cu^\delta$ to any interval of length $u\le1$. Their supports lie in a common compact set. Their potentials converge uniformly on compact sets under weak convergence of $\tau$ within the density bound.
\end{lemma}
\begin{proof}
For $\wt\tau$ invert $y^d$. The bound $kb^p\le B$ controls the other support. Split \eqref{I:mix} at $y=r^{1/d}$ to get $h_\tau(r)\le kr^p+r^{1/d}+Br$ for $r\le1$. For $r>u^{1/4}$ the arcsine law gives the interval mass at most $C\sqrt u/r$. Truncating the logarithm below at $\log u$ therefore costs $O(u^\delta)$ by integrating the mass bound. The mixing formula gives weak convergence, so truncation proves uniform convergence and equicontinuity.
\end{proof}

\subsection{Selecting the measure}
Put $I(\sigma)=-\iint\log|v-w|\dd\sigma(v)\dd\sigma(w)$. Minimize
\[
 \frac12 I(\lambda-\wt\tau)+c\int v^{1/d}\dd\lambda(v)
                         -\int\eta\dd\tau
\]
over $0\le\tau\le\nu$ and positive $\lambda$ of mass $\|\tau\|$ on the common positive interval of Lemma~\ref{I:regular}. Fill noiseless cells and omit them from the last integral. For fixed $\tau$ the unique minimizer in $\lambda$ is $\rho$ by \eqref{I:contact}. Indeed the first variation is nonnegative, and $I(\sigma)>0$ for every nonzero finite-energy difference of mass zero. To see this use
\[
 I(\sigma)=\lim_{\epsilon\downarrow0}\int_0^\infty
       e^{-\epsilon t}\left|\int e^{itv}\dd\sigma(v)\right|^2\frac{\dd t}t .
\]
Subtract the constant Fourier term and integrate to get the kernel $-\tfrac12\log(\epsilon^2+(v-w)^2)$ up to a constant. All comparisons use a measure of continuous potential, so the mutual integrals converge.

After substitution of $\rho$, compactness and Lemma~\ref{I:regular} give a minimum. Cell boundaries have zero mass. Strict convexity between minimizers follows from the same energy identity. The minimum has positive mass if some cell has positive precision. Indeed a small addition to that cell and an equal mass uniformly near zero on the positive side give negative linear cost and quadratic energy.

At positive mass add or remove mass on the positive side proportionally to $\rho$. The cost per unit there is $F_\tau$ by \eqref{I:contact}. At a negative point it is $U(-y^d)-\eta(y)$. Variation within the bounds on $\tau$ gives \eqref{I:choice}. Conversely these inequalities and \eqref{I:contact} make every feasible first variation nonnegative, also at zero mass when all precisions vanish. This proves existence and uniqueness.

\section{Matching upper and lower bounds}
Put $v=t/m^d$, $z_i=-(i/m)^d$, $K_z(v)=z/(z-v)$, $K_\infty=1$, $\dd\mu_m=m^d e^{-mc v^{1/d}}\dd v$. Write $a\lesssim_* b$ if $a\le(2m)^C b$ with $C$ independent of the sample and precisions. Use $\gtrsim_*$ for the reverse bound and $\asymp_*$ for both bounds.

For fixed $I$ the optimal error at $z$ is comparable within a factor two to
\begin{equation}\label{I:duality}
 \inf_{(a_i)}\left\{\frac12\int |R|\dd\mu_m
       +\sum_{i\in I}e^{-m\eta_i}|a_i|\right\},\qquad
 R=K_z-\sum_{i\in I} a_i K_{z_i}.
\end{equation}
For real $z$ there is equality. Centre $h$ at $3/2$. On the product of the ball $\|h-3/2\|_\infty\le1/2$ and the allowed error box, opposite points in the observation kernel give the same answers. The norm of the target restricted to this kernel is a lower bound. Hahn--Banach identifies this with the smallest norm of an extension. Extensions differ by combinations of observations, giving \eqref{I:duality}, attained by applying the coefficients to centred data and restoring the central value. For complex $z$ apply the lower bound to real and imaginary parts separately and combine their coefficients. For adaptive sampling follow the answers at the centre. Both opposite inputs give that same sequence of answers, so the bound applies on the queried indices. Repetition gives no advantage.

\subsection{Discretization}
Round down $m\tau([0,i/m])$ successively and keep indices where the integer increases. Call them $J$, put $n=|J|$ and $D(v)=\prod_{i\in J}(v-z_i)$. A kept cell meets the first inequality of \eqref{I:choice} and a discarded cell of $I$ the second, on sets of positive measure.

\begin{lemma}\label{I:round}
For $d\ge2$ or cells away from zero, $H_\tau(-y^d)$ changes by $O(\log(2m)/m)$ within one cell. Let $P_j$ be monic of degree $j=n,n+1$ with zeros at the mid-quantiles of $\rho/\alpha$. On fixed compact sets,
\begin{align}
 \log|P_j(v)|&\le m\int\log|v-w|\dd\rho(w)+O(\log(2m)),\label{I:poly}\\
 \log|D(v)|&\le m\int\log|v-w|\dd\wt\tau(w)+O(\log(2m)).\notag
\end{align}
Both hold in both directions at distance at least $(2m)^{-C_0}$ from the respective zeros for fixed $C_0$. At a zero the two-sided estimate holds for the derivative. If $\alpha=0$ use $P_1(v)=v$.
\end{lemma}
\begin{proof}
For $p\le1$, scaling $a$ by $r$ gives
\[
 h_\tau'(r)\le C\left(r^{p-1}+r\int_0^{B^{d/2}}
                      \frac{a^p\dd a}{(a^2+r^2)^{3/2}}\right)\le C' r^{p-1}.
\]
The derivative of the first term of \eqref{I:noise} in $x$ is $O(x^{p-1}(1+|\log x|))$ for small $x$, by splitting the integral at $x$. In the cell coordinate $y=x^p$ this gives $O(1+|\log y|)$. Away from zero the derivative is bounded for every $p$. In the second term the varying part integrates $\log|y^d-u^d|$ against $\dd\tau(u)$. Within twice the cell length of the cell use $|y^d-u^d|\ge C|y-u|^{\max(d,1)}$. Farther away the derivative in $y$ is bounded by $C/|y-u|$ for $d\ge1$, also for $d<1$ away from zero.

The zero counts on each interval differ from the corresponding masses multiplied by $m$ by $O(1)$. Truncate the logarithm below at $-C_1\log(2m)$ for large fixed $C_1$. Its variation on the common compact interval is $O(\log(2m))$. Integrate by parts and apply Lemma~\ref{I:regular} to remove the truncation in the integral. The argument allows removal of a single zero. Adjacent quantiles and the first quantile above zero enclose mass at least $1/(4m)$ if $n\ge1$, so the mass bound gives separation by inverse powers. For a single zero no pairwise separation is needed.
\end{proof}

In consequence
\begin{equation}\label{I:cells}
 e^{mH_\tau(z_i)}\lesssim_* e^{m\eta_i}\quad(i\in J),\qquad
 e^{m\eta_i}\lesssim_* e^{mH_\tau(z_i)}\quad(i\in I\setminus J).
\end{equation}
When $d<2$ and the precisions are bounded below, all sampled cells near zero are filled by equicontinuity and $H_\tau(0)=0$.

For arbitrary $d$ and $\eta_i\ge0$ there is another version of \eqref{I:rate} and its complex counterpart. Use any $\tau$ of constant density $s_i\in[0,1]$ on each sampled cell, zero elsewhere, satisfying
\[
 s_i=\min\{1,\max\{0,s_i+\eta_i-H_\tau(z_i)\}\}.
\]
Such a vector exists by Lemma~\ref{I:regular} and Brouwer's theorem. Noiseless cells have $s_i=1$. This gives \eqref{I:cells} directly.

\begin{proof}[Proof of the rates in Theorem~\ref{I:main}]\markpf{main}
At infinity take $R=P_n/D$ in \eqref{I:duality}. Partial fractions give $|a_i|=|P_n(z_i)/(z_iD'(z_i))|$ on $J$ and zero elsewhere. From \eqref{I:poly} and \eqref{I:contact},
\begin{equation}\label{I:upper}
 |R(v)| e^{-mc v^{1/d}}\lesssim_* e^{-mF_\tau}\quad(v\ge0),
 \qquad |a_i|\lesssim_* e^{m(H_\tau(z_i)-F_\tau)}.
\end{equation}
The poles stay at least $m^{-d}$ from the positive interval. Beyond a fixed large constant every factor of $P_n/D$ has modulus at most one when paired, so half the exponential weight suffices there. Integrate and apply \eqref{I:cells}. For finite $z$ take
\[
             R(v)=K_z(v)\frac{P_n(v)/D(v)}{P_n(z)/D(z)} .
\]
The residue at $z$ agrees with that of $K_z$. Since $|P_n(z)/D(z)|\asymp_* e^{mU(z)}$, the bound changes by the required factor $e^{-mU(z)}$.

Conversely take arbitrary coefficients in \eqref{I:duality} and call the expression in braces $E$. Throughout the common positive interval,
\begin{equation}\label{I:point}
                   |R(v)|\lesssim_* E e^{mc v^{1/d}} .
\end{equation}
Indeed on $[v,v+(2m)^{-C}]$ for large fixed $C$ the weight and modulus of the full denominator vary by bounded factors. For the denominator sum logarithmic derivatives, each $O(m^d+1)$. Markov's inequality bounds the supremum of the numerator by $O((1+|I|)^2)$ times its mean absolute value on this interval.

Set $W=P_{n+1}$ at infinity and $W=P_n$ for finite $z$. Consider $R(v)D(v)/W(v)$. In the first case its coefficient of $1/v$ at infinity is one. In the second it is $O(v^{-2})$ and its residue at $z$ has modulus $|zD(z)/W(z)|\asymp_* e^{-mU(z)}$. At each zero $w$ of $W$, \eqref{I:point}, \eqref{I:poly} and equality in \eqref{I:contact} give
\[
 |R(w)D(w)/W'(w)|\lesssim_* E\exp(m(cw^{1/d}-U(w)))=E e^{mF_\tau}.
\]
At a discarded pole $z_i$, \eqref{I:cells} gives the same bound since
\[
 |a_i z_i D(z_i)/W(z_i)|\lesssim_* E\exp(m(\eta_i-U(z_i))).
\]
The kept poles cancel. Summing residues proves both lower bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:design}]\markpf{design}
Run an adaptive rule on the exact replies for $h=3/2$. Let $I$ be the set of queried indices, ignoring repetitions. For every $u$ with $\|u\|_\infty\le1/2$ and
\[
   \left|\int\frac{u(t)}{1+i^{-d}t}\dd\mu(t)\right|\le e^{-m\eta}
                         \qquad(i\in I),
\]
the densities $3/2\pm u$ yield precisely these replies by opposite allowed errors. Induction over queries gives the same stopping decision and the same estimate. The two target values differ by $2|\int u\dd\mu|$. By the real duality formula above, the supremum of this half-difference is the fixed-set minimax error. Its measure from Theorem~\ref{I:main} is feasible in \eqref{I:opt} by Lemma~\ref{I:compute} and \eqref{I:choice}. This proves the adaptive lower bound.

Compactness and Lemma~\ref{I:regular} give a maximizing $\tau$. Round cumulative masses on the available cells, dropping the final fractional cell beyond $\lfloor Bm\rfloor/m$. The count discrepancy stays bounded and at most $m$ indices are used. Feasibility gives the first inequality in \eqref{I:cells}, which suffices for the upper bound. In the noiseless case evaluate \eqref{I:mass} at the minimizer for the rightmost unit interval. Strict increase of the integrand gives strict optimality.
\end{proof}
\begin{research}\label{question-1}
For $d=2$, $c=2\pi$, $B>1$ and $0<\eta<\infty$, determine the maximizing measures in \eqref{I:opt}. When can a strict fraction of the sampling budget attain the optimum?
\end{research}

\section{How many moments do the samples determine?}\label{I:momsec}

Write $\cR_j$ for the minimax error in estimating
\[
 T_j=\frac{(-1)^j f^{(j)}(0)}{j!\int t^j\dd\mu(t)}
     =\frac{\int t^j h(t)\dd\mu(t)}{\int t^j\dd\mu(t)} .
\]
Without observations the error is $1/2$. In the scaled variable $v$ the mass for this moment concentrates at the maximum of $\theta\log v-q(v)$, where
\[
 \theta=j/m,\quad q(v)=cv^{1/d},\quad s=(d\theta/c)^d,\quad
 D_\theta=\theta\log s-q(s).
\]
We take $D_0=0$. The interval of equality in \eqref{I:contact} ends at $a=b^2$. Put
\[
 \Theta=\frac{c}{d}a^{1/d},\qquad
 E_\tau(\theta)=
 \begin{cases}
 F_\tau,&\theta=0,\\
 D_\theta+\displaystyle\max_{w\ge s}\{H_\tau(w)-\theta\log w\},&0<\theta<\Theta,\\
 0,&\theta>0,\ \theta\ge\Theta .
 \end{cases}
\]

\begin{maintheorem}\label{I:moments}
Use either choice of measure in Theorem~\ref{I:main} in its stated range. Uniformly for $0\le j\le C m$,
\begin{equation}\label{I:mexp}
                   -\log\cR_j=m E_\tau(j/m)+O(\log(2m)).
\end{equation}
The same exponent holds for recovering $(T_0,\ldots,T_j)$ in the maximum norm. For $0<\theta<\Theta$ the maximum occurs at the unique $w>a$ with $w U'(w)=\theta$. The rate decreases strictly from $F_\tau$ to zero if $\tau\ne0$.

For $j/m$ and $a$ in compact subintervals of $(0,\infty)$, and any $\epsilon>0$,
\begin{equation}\label{I:mwindow}
 2\cR_j=\Pr\{\Gamma(d(j+1),1)>md\Theta\}+O_\epsilon(m^{-1/6+\epsilon}),
\end{equation}
where the gamma variable has unit rate. In particular at $j=m\Theta+u\sqrt m+O(1)$ the right side is $\Phi(u\sqrt{d/\Theta})+o(1)$ for bounded $u$, with $\Phi$ the standard normal distribution function.
\end{maintheorem}

For the samples of Theorem~\ref{I:threshold} at precision $\eta\ge M$ the transition is at $\Theta=\pi/\sqrt8=1.11072\ldots$. Thus $m$ samples determine more than $m$ successive normalized moments with exponentially small error. Beyond any fixed larger ratio the error tends to $1/2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{scope}[x=5.2cm,y=.635cm]
\draw[ax] (0,0)--(1.285,0)node[right]{$\theta$};
\draw[ax] (0,0)--(0,5.86) node[right]{$E_\nu(\theta)/\log2$};
\foreach \y in {1,3,5} \draw[ink](0,\y)--++(-.018,0)node[left]{$\y$};
\foreach \x/\t in {0/0,.5/{.5},1/1}\draw[ink](\x,0)--++(0,-.13)node[below]{$\t$};
\draw[sea,dashed](1.11072,0)--(1.11072,4.7)node[above]{$\Theta$};
\draw[ink,line width=1.1pt]plot coordinates{(0.000000,5.086213)(0.008957,4.848583)(0.017915,4.664882)(0.026872,4.501654)(0.035830,4.351786)(0.044787,4.211903)(0.053745,4.080017)(0.062702,3.954813)(0.071659,3.835358)(0.080617,3.720956)(0.089574,3.611065)(0.098532,3.505252)(0.107489,3.403165)(0.116447,3.304511)(0.125404,3.209040)(0.134361,3.116540)(0.143319,3.026828)(0.152276,2.939741)(0.161234,2.855139)(0.170191,2.772896)(0.179149,2.692898)(0.188106,2.615044)(0.197063,2.539243)(0.206021,2.465412)(0.214978,2.393474)(0.223936,2.323359)(0.232893,2.255005)(0.241850,2.188351)(0.250808,2.123342)(0.259765,2.059929)(0.268723,1.998062)(0.277680,1.937699)(0.286638,1.878797)(0.295595,1.821318)(0.304552,1.765224)(0.313510,1.710481)(0.322467,1.657056)(0.331425,1.604918)(0.340382,1.554038)(0.349340,1.504386)(0.358297,1.455938)(0.367254,1.408666)(0.376212,1.362546)(0.385169,1.317554)(0.394127,1.273669)(0.403084,1.230867)(0.412042,1.189128)(0.420999,1.148432)(0.429956,1.108758)(0.438914,1.070087)(0.447871,1.032401)(0.456829,0.995681)(0.465786,0.959909)(0.474744,0.925069)(0.483701,0.891143)(0.492658,0.858114)(0.501616,0.825967)(0.510573,0.794684)(0.519531,0.764251)(0.528488,0.734651)(0.537446,0.705869)(0.546403,0.677891)(0.555360,0.650701)(0.564318,0.624284)(0.573275,0.598626)(0.582233,0.573713)(0.591190,0.549529)(0.600147,0.526062)(0.609105,0.503297)(0.618062,0.481221)(0.627020,0.459819)(0.635977,0.439078)(0.644935,0.418986)(0.653892,0.399528)(0.662849,0.380692)(0.671807,0.362465)(0.680764,0.344834)(0.689722,0.327787)(0.698679,0.311312)(0.707637,0.295395)(0.716594,0.280027)(0.725551,0.265194)(0.734509,0.250885)(0.743466,0.237088)(0.752424,0.223793)(0.761381,0.210989)(0.770339,0.198664)(0.779296,0.186809)(0.788253,0.175412)(0.797211,0.164465)(0.806168,0.153955)(0.815126,0.143875)(0.824083,0.134215)(0.833041,0.124964)(0.841998,0.116115)(0.850955,0.107658)(0.859913,0.099585)(0.868870,0.091886)(0.877828,0.084555)(0.886785,0.077582)(0.895743,0.070960)(0.904700,0.064681)(0.913657,0.058739)(0.922615,0.053124)(0.931572,0.047831)(0.940530,0.042852)(0.949487,0.038181)(0.958445,0.033812)(0.967402,0.029736)(0.976359,0.025950)(0.985317,0.022446)(0.994274,0.019218)(1.003232,0.016261)(1.012189,0.013569)(1.021146,0.011137)(1.030104,0.008960)(1.039061,0.007031)(1.048019,0.005347)(1.056976,0.003902)(1.065934,0.002692)(1.074891,0.001711)(1.083848,0.000956)(1.092806,0.000422)(1.101763,0.000105)(1.110721,0.000000)};
\fill[sea](1.11072,0)circle(1.75pt);
\end{scope}
\begin{scope}[xshift=8.1cm,x=7.4cm,y=3.23cm]
\draw[ax](0,0)--(.9,0)node[right]{$\theta$};
\draw[ax](0,0)--(0,1.15)node[right]{fraction beyond $b^2$};
\foreach \y/\z in {.5/{.5},1/1}\draw[ink](0,\y)--++(-.012,0)node[left]{$\z$};
\foreach \x/\t in {.05/.75,.3/1,.55/1.25,.8/1.5} \draw[ink](\x,0)--++(0,-.026)node[below]{$\t$};
\draw[ink!35,dotted](0,.5)--(.84,.5);
\draw[sea,dashed](.41072,0)--(.41072,1.02);
\draw[rust,thick]plot coordinates{(0.000000,0.000903)(0.006720,0.001100)(0.013440,0.001335)(0.020160,0.001614)(0.026880,0.001944)(0.033600,0.002333)(0.040320,0.002790)(0.047040,0.003324)(0.053760,0.003947)(0.060480,0.004670)(0.067200,0.005507)(0.073920,0.006472)(0.080640,0.007580)(0.087360,0.008848)(0.094080,0.010295)(0.100800,0.011938)(0.107520,0.013800)(0.114240,0.015900)(0.120960,0.018263)(0.127680,0.020910)(0.134400,0.023868)(0.141120,0.027161)(0.147840,0.030815)(0.154560,0.034856)(0.161280,0.039310)(0.168000,0.044205)(0.174720,0.049565)(0.181440,0.055416)(0.188160,0.061784)(0.194880,0.068692)(0.201600,0.076162)(0.208320,0.084215)(0.215040,0.092869)(0.221760,0.102142)(0.228480,0.112046)(0.235200,0.122594)(0.241920,0.133792)(0.248640,0.145647)(0.255360,0.158158)(0.262080,0.171324)(0.268800,0.185139)(0.275520,0.199592)(0.282240,0.214670)(0.288960,0.230354)(0.295680,0.246622)(0.302400,0.263450)(0.309120,0.280806)(0.315840,0.298658)(0.322560,0.316969)(0.329280,0.335699)(0.336000,0.354806)(0.342720,0.374244)(0.349440,0.393965)(0.356160,0.413920)(0.362880,0.434059)(0.369600,0.454328)(0.376320,0.474675)(0.383040,0.495047)(0.389760,0.515390)(0.396480,0.535653)(0.403200,0.555783)(0.409920,0.575732)(0.416640,0.595449)(0.423360,0.614888)(0.430080,0.634006)(0.436800,0.652761)(0.443520,0.671113)(0.450240,0.689028)(0.456960,0.706473)(0.463680,0.723418)(0.470400,0.739839)(0.477120,0.755712)(0.483840,0.771021)(0.490560,0.785748)(0.497280,0.799884)(0.504000,0.813419)(0.510720,0.826349)(0.517440,0.838671)(0.524160,0.850389)(0.530880,0.861504)(0.537600,0.872025)(0.544320,0.881959)(0.551040,0.891319)(0.557760,0.900118)(0.564480,0.908371)(0.571200,0.916094)(0.577920,0.923306)(0.584640,0.930025)(0.591360,0.936271)(0.598080,0.942065)(0.604800,0.947428)(0.611520,0.952380)(0.618240,0.956945)(0.624960,0.961142)(0.631680,0.964994)(0.638400,0.968521)(0.645120,0.971744)(0.651840,0.974683)(0.658560,0.977357)(0.665280,0.979785)(0.672000,0.981985)(0.678720,0.983974)(0.685440,0.985770)(0.692160,0.987387)(0.698880,0.988840)(0.705600,0.990143)(0.712320,0.991310)(0.719040,0.992352)(0.725760,0.993281)(0.732480,0.994108)(0.739200,0.994842)(0.745920,0.995492)(0.752640,0.996068)(0.759360,0.996576)(0.766080,0.997023)(0.772800,0.997417)(0.779520,0.997763)(0.786240,0.998065)(0.792960,0.998330)(0.799680,0.998561)(0.806400,0.998762)(0.813120,0.998937)(0.819840,0.999088)(0.826560,0.999220)(0.833280,0.999333)(0.840000,0.999431)};
\draw[ink,line width=1.1pt]plot coordinates{(0.000000,0.000000)(0.005793,0.000000)(0.011586,0.000000)(0.017379,0.000000)(0.023172,0.000000)(0.028966,0.000000)(0.034759,0.000000)(0.040552,0.000000)(0.046345,0.000000)(0.052138,0.000000)(0.057931,0.000000)(0.063724,0.000000)(0.069517,0.000000)(0.075310,0.000000)(0.081103,0.000000)(0.086897,0.000000)(0.092690,0.000000)(0.098483,0.000000)(0.104276,0.000000)(0.110069,0.000000)(0.115862,0.000000)(0.121655,0.000000)(0.127448,0.000000)(0.133241,0.000000)(0.139034,0.000000)(0.144828,0.000000)(0.150621,0.000000)(0.156414,0.000000)(0.162207,0.000000)(0.168000,0.000000)(0.173793,0.000000)(0.179586,0.000000)(0.185379,0.000000)(0.191172,0.000001)(0.196966,0.000001)(0.202759,0.000003)(0.208552,0.000005)(0.214345,0.000009)(0.220138,0.000017)(0.225931,0.000030)(0.231724,0.000052)(0.237517,0.000089)(0.243310,0.000149)(0.249103,0.000245)(0.254897,0.000396)(0.260690,0.000630)(0.266483,0.000985)(0.272276,0.001515)(0.278069,0.002291)(0.283862,0.003409)(0.289655,0.004993)(0.295448,0.007195)(0.301241,0.010207)(0.307034,0.014257)(0.312828,0.019608)(0.318621,0.026562)(0.324414,0.035447)(0.330207,0.046611)(0.336000,0.060408)(0.341793,0.077179)(0.347586,0.097231)(0.353379,0.120817)(0.359172,0.148114)(0.364966,0.179196)(0.370759,0.214024)(0.376552,0.252429)(0.382345,0.294109)(0.388138,0.338634)(0.393931,0.385452)(0.399724,0.433918)(0.405517,0.483312)(0.411310,0.532878)(0.417103,0.581854)(0.422897,0.629511)(0.428690,0.675181)(0.434483,0.718288)(0.440276,0.758363)(0.446069,0.795066)(0.451862,0.828179)(0.457655,0.857614)(0.463448,0.883393)(0.469241,0.905640)(0.475034,0.924560)(0.480828,0.940417)(0.486621,0.953515)(0.492414,0.964179)(0.498207,0.972738)(0.504000,0.979509)(0.509793,0.984790)(0.515586,0.988851)(0.521379,0.991930)(0.527172,0.994232)(0.532966,0.995929)(0.538759,0.997163)(0.544552,0.998048)(0.550345,0.998673)(0.556138,0.999110)(0.561931,0.999410)(0.567724,0.999614)(0.573517,0.999751)(0.579310,0.999841)(0.585103,0.999900)(0.590897,0.999938)(0.596690,0.999962)(0.602483,0.999977)(0.608276,0.999986)(0.614069,0.999992)(0.619862,0.999995)(0.625655,0.999997)(0.631448,0.999998)(0.637241,0.999999)(0.643034,1.000000)(0.648828,1.000000)(0.654621,1.000000)(0.660414,1.000000)(0.666207,1.000000)(0.672000,1.000000)(0.677793,1.000000)(0.683586,1.000000)(0.689379,1.000000)(0.695172,1.000000)(0.700966,1.000000)(0.706759,1.000000)(0.712552,1.000000)(0.718345,1.000000)(0.724138,1.000000)(0.729931,1.000000)(0.735724,1.000000)(0.741517,1.000000)(0.747310,1.000000)(0.753103,1.000000)(0.758897,1.000000)(0.764690,1.000000)(0.770483,1.000000)(0.776276,1.000000)(0.782069,1.000000)(0.787862,1.000000)(0.793655,1.000000)(0.799448,1.000000)(0.805241,1.000000)(0.811034,1.000000)(0.816828,1.000000)(0.822621,1.000000)(0.828414,1.000000)(0.834207,1.000000)(0.840000,1.000000)};
\draw[rust,->](.14,.61)--(.273,.222);
\node[rust]at(.145,.684){$m=32$};
\draw[ink,->](.627,.365)--(.431,.693);
\node[ink]at(.665,.30){$m=256$};
\fill[sea](.41072,0)circle(1.75pt)node[below]{$\Theta$};
\end{scope}
\end{tikzpicture}
\caption{The inverse-square grid at full precision. The rate on the left vanishes at $\Theta=\pi/\sqrt8$. On the right the gamma tails in \eqref{I:mwindow} give the fractions of the moments carried by $v>1/8$, with $j=m\theta$ varied continuously. The transition has width of order $m^{-1/2}$ in $\theta$.}\label{I:f:moments}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{I:moments}]\markpf{moments}
Set $N_j=\int v^j\dd\mu_m\asymp_* e^{mD_\theta}$ by the gamma integral and Stirling's formula. Use \eqref{I:duality} with target $v^j$ and divide by $N_j$. At $j=0$ this is Theorem~\ref{I:main} up to a constant. For $w>a$,
\[
 wU'(w)=\int\frac{v}{w-v}\dd\rho(v)+\int\frac{y^d}{w+y^d}\dd\tau(y).
\]
For $a>0$ this decreases from $\Theta$ to zero by the derivative formula in Lemma~\ref{I:compute}. On $[s,a]$ the objective increases if $s<a$. Differentiating at the maximum gives $E_\tau'(\theta)=\log(s/w)$. Its endpoint values follow by continuity, using $U(w)\to0$ at infinity.

\smallskip\noindent\emph{Approximation below the transition.}
For $0<\theta<\Theta$ take the maximizing $w$. Write $P=P_n$, $R=P/D$ and let $v_\ell$ be the zeros of $P$. Define
\[
 G(u)=\frac{\prod_{i\in J}(1-z_i u)}{\prod_\ell(1-v_\ell u)},\qquad
 Q_j(v)=[u^j]\frac{G(u)}{1-vu}.
\]
Then $v^j-RQ_j$ is a combination of the sampled kernels since $Q_j$ is the polynomial part of $v^j/R$ at infinity. Positivity of the series gives
\begin{equation}\label{I:polypart}
 |Q_j(v)|\le w^j G(1/w)\asymp_* w^j e^{-mU(w)}
                   \quad (|v|\le w\ \text{or}\ v=z_i,\ i\in J).
\end{equation}
At a pole one numerator factor cancels. The last quantile lies at inverse polynomial distance from $a$ by Lemma~\ref{I:regular} when $n\ge1$. Thus Lemma~\ref{I:round} applies up to $a$, and for large $w$ one uses $\log(1-v/w)$ in the count estimate. For $v>w$ summing the entire series gives $0\le R(v)Q_j(v)\le v^j$. The integral of $v^j$ there is $\lesssim_* \exp(m(\theta\log w-q(w)))$ since $w\ge s$ and $w=O(m+1)$ by the equation for $w$. Indeed the exponent decreases there and beyond a fixed large multiple of $1+w$ one can retain half the weight for integration. Now \eqref{I:upper}, \eqref{I:cells} and $q(w)-U(w)\ge F_\tau$ give the upper error bound. For $\theta\ge\Theta$ the centre estimate suffices.

\smallskip\noindent\emph{A residue at infinity.}
For any coefficients put $A=\sum a_iK_{z_i}$ and let $V$ denote the cost in \eqref{I:duality} for $v^j-A$, before normalization. Add a single node $x=\max(a,s)$ to the zeros of $P$. In
\[
                    (v^j-A(v))\frac{D(v)}{(v-x)P(v)}
\]
the coefficient of $1/v$ is $g_j=[u^j]\bigl(G(u)/(1-xu)\bigr)$. The residues at the old nodes and discarded poles are $\lesssim_* V e^{mF_\tau}$ as before. Indeed \eqref{I:point} still holds since the numerator has degree $O(m)$, and $x$ has inverse polynomial separation from the old nodes and the poles. The residue at $x$ is $\lesssim_* V e^{m(q(x)-U(x))}$. The latter bound therefore applies to $g_j$.

To bound $g_j$ from below take $0<u<1/x$ for which the probabilities proportional to $g_k u^k$ have mean $j$. Their generating function is a product of Bernoulli and geometric generating functions. The mean increases from zero to infinity and the second moment is $O((j+1)^2)$. The probabilities are log concave, since the triangular Toeplitz matrices of the factors have nonnegative minors of order two and convolution multiplies the matrices. The probability at $j$ is at least an inverse power of $j+1$. Indeed if it is below $1/2$, the expected positive and negative deviations are equal and at least $1/4$. Cauchy--Schwarz gives probability at least $c_0/(j+1)^2$ on each side. Truncating at a sufficiently large multiple of $(j+1)^4$ preserves half these bounds, so log concavity gives the assertion. Consequently
\[
 g_j\gtrsim_{*} u^{-j} G(u)
   \gtrsim_{*}\exp\left(m\inf_{w\ge x}\{\theta\log w-U(w)\}\right).
\]
For $x=a$ this proves the reverse bound in \eqref{I:mexp}. For $x=s\ge a$ the infimum occurs at $s$ and gives $V\gtrsim_{*} N_j$. The last coordinate supplies the lower bound for the vector. The separate upper estimates hold simultaneously and $E_\tau$ is nonincreasing.

\smallskip\noindent\emph{The part of the moment outside the interval.}
Take $0<\epsilon<1/6$ and $\delta=m^{-2/3+\epsilon}$. Lemma~\ref{I:compute} gives, uniformly near $a$,
\begin{equation}\label{I:edge}
 q(v)-H_\tau(v)\asymp(v-a)^{3/2}\quad(v>a),\qquad
 \rho'(v)\asymp(a-v)^{1/2}\quad(v<a).
\end{equation}
For the first estimate integrate the missing part of the derivative, from $b$ to $\sqrt v$, and for the second integrate the arcsine density from $\sqrt v$ to $b$. The mixing derivative is bounded above and away from zero near $b$.

Suppose $V\le N_j$, so $\int|A|\dd\mu_m\le3N_j$. Expand $A/R$ in partial fractions. Its only poles are the quantiles and the discarded poles, with residues $\lesssim_* N_j e^{mF_\tau}$ by the same argument as for $v^j-A$. It vanishes at infinity. Thus for $v\ge a+\delta$,
\[
 |A(v)|e^{-mq(v)}\lesssim_*N_j e^{-m(q(v)-H_\tau(v))}.
\]
This has integral $O_K(m^{-K}N_j)$ for every $K$, using \eqref{I:edge}, the strict increase of the gap and the growth of $q$. Hence $2\cR_j$ is at least the fraction of the moment above $a+\delta$ up to this error after division by $N_j$.

\smallskip\noindent\emph{Recovering the interior.}
Choose $\ell>0$ with $4\ell<\min(a,s)$ uniformly. Let $\chi$ be a smooth cutoff between zero and one, equal to one on $[2\ell,a-2\delta]$, supported in $[\ell,a-\delta]$, with derivatives of order $r$ bounded by $C_r\delta^{-r}$. We approximate $v^j\chi(v)$ to arbitrary algebraic accuracy in the cost norm.

For $z=x+iy$ extend $\chi$ by
\[
 X(z)=\psi(y/\delta)\sum_{r=0}^N\frac{(iy)^r}{r!}\chi^{(r)}(x),
\]
where $\psi$ is smooth, supported in $(-1/2,1/2)$ and one near zero. Then
$|\bar\partial X|\le C_N\delta^{-1}(|y|/\delta)^N$.
On this rectangle,
\[
 U(x+iy)-U(x)\ge c_1\sqrt\delta\,|y|-C_1 y^2 .
\]
Indeed the positive part gains at least the mass within $|y|$ of $x$ times $\frac12\log2$ by \eqref{I:edge} and the interior density bound. The negative support stays a fixed distance away. The same truncation as in Lemma~\ref{I:round} gives
\[
 \frac{|z|^j}{|R(z)|}
   \lesssim_* N_j e^{mF_\tau}
              (1+|y|^{-1})e^{-c_2m\sqrt\delta\,|y|}.
\]
For the lower bound on $|P(z)|$ omit its nearest zero before truncation, then restore the factor, of modulus at least $|y|$. Also $|z|^j\le x^j e^{O(my^2)}$.

Interpolate $v^j\chi(v)$ at the zeros of $P$ by a fraction $A_0$ with denominator $D$ and numerator of degree below $n$. The Cauchy--Green formula gives
\[
 v^j\chi(v)-A_0(v)
   =\frac{R(v)}{\pi}\int_{\CC}
       \frac{z^j\bar\partial X(z)}{R(z)(v-z)}\dd x\dd y .
\]
Indeed subtraction from the ordinary formula leaves a proper fraction with poles among the $z_i$, $i\in J$, and the displayed error vanishes at the nodes. For real $v$ the integral in absolute value is at most
\[
 C_N m^{C_2}N_j e^{mF_\tau}
                 (m\delta^{3/2})^{1-N},
\]
using $|v-z|\ge|y|$ and integrating in $y$. The exponent $C_2$ is independent of $N$. The same estimate at a kept pole bounds the corresponding coefficient after multiplication by $|\operatorname{Res}_{z_i}R/z_i|$. Since $m\delta^{3/2}=m^{3\epsilon/2}$, \eqref{I:upper} and \eqref{I:cells} give cost $O_K(m^{-K}N_j)$ on choosing $N$ large enough.

The fraction below $2\ell$ is exponentially small. Under the probability $v^j\dd\mu_m/N_j$ the variable $m q(v)$ has the indicated gamma law. Its density in $v$ near $a$ is $O(\sqrt m)$ by Stirling's formula, so the strip $[a-2\delta,a+\delta]$ costs $O(\sqrt m\,\delta)$. This proves \eqref{I:mwindow}. The normal limit follows by centring and scaling the gamma variable.
\end{proof}

\begin{corollary}\label{I:mdesign}
In Theorem~\ref{I:design} the optimum exponent for $T_j$ is given by the same maximization with $E_\tau(j/m)$ in place of $F_\tau$. In the absence of noise the rightmost unit interval maximizes the transition index $\Theta$ and is uniquely optimal for every positive rate. For a fixed nonzero grid measure $\nu$ and $0\le\theta<\Theta_\nu$, the precision threshold for the noiseless rate is the same for every such $\theta$.
\end{corollary}
\begin{proof}\markpf{mdesign}
The centre path and rounding arguments in Theorem~\ref{I:design} apply unchanged, since \eqref{I:polypart} uses only the kept poles for the upper bound. For fixed $\theta>0$ the rate is the positive part of $D_\theta+\sup_{w\ge s}(H_\tau(w)-\theta\log w)$, continuous by Lemma~\ref{I:regular}. Integrating the missing part of the derivative in Lemma~\ref{I:compute} by parts gives
\[
 q(x^2)-H_\tau(x^2)=
 2\int_0^x\left[kr^p-\int\frac{y^{d/2}\dd\tau(y)}
                              {\sqrt{y^d+r^2}}\right]_+
                 \frac{x\dd r}{r\sqrt{x^2-r^2}} .
\]
Adding mass or moving it to the right increases $b$ strictly and increases $H_\tau$ strictly beyond the old endpoint. Evaluate at the old maximizing $w$ whenever the old rate is positive. The case $\theta=0$ follows from \eqref{I:mass}. Thus retaining any positive noiseless rate requires $\tau=\nu$, equivalent to the precision condition in Theorem~\ref{I:distance}.
\end{proof}

\section{Positive interpolation}
Let $r_I$ be the maximum-norm distance from the samples to real data with no representation by a finite positive measure on $[0,\infty)$ in place of $h\dd\mu$ in \eqref{I:model}.

\begin{maintheorem}\label{I:distance}
For every nonempty $I$ uniformly in \eqref{I:model},
\[
             -\log r_I=m\max_{i\in I} H_\nu(z_i)+O(\log(2m)).
\]
For $d=2$ this holds also for a fixed finite positive measure with arbitrary restriction to $[0,T]$ and density between $(1+t)^{-C}e^{-c\sqrt t}$ and $(1+t)^C e^{-c\sqrt t}$ above $T$, for fixed $T,C>0$.

For fixed nonzero $\nu$ and the model \eqref{I:model}, a common positive precision retains the noiseless exponent precisely when $\eta\ge\max_{y\ge0} H_\nu(-y^d)$. For $d\ge2$ this continuum maximum can replace the discrete one above.
\end{maintheorem}
\begin{proof}\markpf{distance}
Use $\tau=\nu$, $J=I$, $n=|I|$. Write $\lambda_m$ for the measure after scaling. Convex separation gives
\[
 r_I=\inf_{\substack{\deg Q<n,\ Q\ne0\\ Q\ge0\ \mathrm{on}\ [0,\infty)}}
 \frac{\int Q(v)/D(v)\dd\lambda_m(v)}
      {\sum_{i\in I}|Q(z_i)/(z_iD'(z_i))|}.
\]
Indeed the fractions $K_{z_i}$ span all numerators of degree below $n$ over $D$. A functional is nonnegative on each point mass precisely when $Q\ge0$. Its norm is the displayed sum by partial fractions. The cone has full dimension by linear independence, and a convex set contains the interior of its closure. Thus taking the closure does not change the radius.

Normalize the numerator integral to one. Interpolate $Q$ at the $n$ zeros of $P_n$. At each zero $w$, \eqref{I:point} applied to $Q/D$ gives $|Q(w)|\lesssim_* |D(w)|e^{mcw^{1/d}}$. Lagrange interpolation and \eqref{I:poly} give
\[
 \left|\frac{Q(z_i)}{z_iD'(z_i)}\right|
 \lesssim_* e^{mU(z_i)}\max_w \exp(m(cw^{1/d}-U(w)))=e^{mH_\nu(z_i)}.
\]
Conversely take $Q$ to be the square of the monic polynomial with $\lfloor(n-1)/2\rfloor$ mid-quantile zeros of $\rho/\alpha$. Its doubled counts still have bounded discrepancy. Its integral against $\dd\lambda_m/D$ is $\lesssim_*e^{-mF_\nu}$ by \eqref{I:upper}, and every summand of the denominator is $\asymp_* e^{mU(z_i)}$.

In the extended case the integral estimate persists by the upper density bound and the uniform estimate on the compact part. Translate the interpolation nodes $w$ to $w+T/m^2$. Estimate \eqref{I:point} holds there with polynomial loss by the lower density bound on the right intervals. The exponential changes by at most $e^{c\sqrt T}$ and $D(w+T/m^2)/D(w)\le\prod_{i\ge1}(1+T/i^2)$. The translated nodal polynomial at $z_i$ is $P_n(z_i-T/m^2)$. Its log potential changes by $O(\log(2m)/m)$ by the first term of \eqref{I:noise} and the proof of Lemma~\ref{I:round}, since $\sqrt{-z_i}$ moves by at most $\sqrt T/m$. Pairwise spacings are unchanged.

Finally \eqref{I:mass} gives strict increase under any nonzero addition to $\tau$ by evaluation at the larger measure's minimizer. So $F_\tau=F_\nu$ requires $\tau=\nu$. Apply \eqref{I:choice}, continuity, the gap assertion of Lemma~\ref{I:compute} and the cell estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:threshold}]\markpf{threshold}
To compute the curve in Figure~\ref{I:f:rate}, for $d=2$, $c>0$ and the full unit interval put $K=1+c/\pi$. Then
\[
 h_\nu(r)=Kr+1-\sqrt{1+r^2},\qquad b=(K^2-1)^{-1/2},\qquad
 F_\nu=2\operatorname{arcosh} K
\]
by \eqref{I:mix} and \eqref{I:mass}. For $0<y<1$ put $H(y)=H_\nu(-y^2)$. The integral subtracted in \eqref{I:noise} is $(1+y)\log(1+y)+(1-y)\log(1-y)$. Thus
\begin{align*}
 \tfrac12 H'(y)&=\int_0^b\frac{K-r/\sqrt{1+r^2}}{\sqrt{r^2+y^2}}\dd r-\atanh y\\
 &=K\asinh(b/y)-\atanh\left(\frac{\sqrt{b^2+y^2}}{\sqrt{1+b^2}}\right).
\end{align*}
The first line decreases from $+\infty$ to $-\infty$. Differentiation and the value at zero give
\[
 H(y)-yH'(y)=2\atanh\left(\frac{y\sqrt{1+b^2}}{\sqrt{b^2+y^2}}\right).
\]
For $K=3$ the critical point has $v=y^2$ satisfying
$(4v^2+7v+1)(8v^2-4v-1)=0$ by taking hyperbolic cosines and squaring. Thus $v=(1+\sqrt3)/4$. There $\cosh H=(1+17v)/(1-v)=19+12\sqrt3$. Apply Theorems~\ref{I:main} and \ref{I:distance}. For $\eta<M$ the measure in \eqref{I:choice} differs from $\nu$ and is independent of $m$.
\end{proof}

\section{Analytic perturbations}
\begin{maintheorem}\label{I:perturb}
Let $f_i$ be arbitrary at finitely many indices and for all sufficiently large $i$ let
\[
 f_i=A(i^{-2})+\int_0^\infty (1+t/i^2)^{-1}\dd\lambda(t).
\]
Here $A$ is analytic at zero, $\lambda$ is a finite signed measure, and above a fixed $T$ its variation is bounded by $(1+t)^C e^{-c\sqrt t}\dd t$. For the same precisions as in Theorem~\ref{I:main} with $d=2$, the uncentred sum of the noisy data with coefficients from \eqref{I:upper} estimates $A(0)+\int\dd\lambda$ with error $\lesssim_*e^{-mF_\tau}$. More generally write
\[
 C_j=(-1)^j[x^j]A(x)+\int t^j\dd\lambda(t).
\]
For $0\le j\le C m$ linear estimates recover $C_j$ with absolute error
\[
           \lesssim_* e^{-m E_\tau(j/m)}
                      \int_0^\infty t^j e^{-c\sqrt t}\dd t.
\]
Constants can depend on the fixed sequence.
\end{maintheorem}
\begin{proof}\markpf{perturb}
The integral and noise are covered by \eqref{I:upper}, as in Theorem~\ref{I:distance}. Choose a fixed large nonintegral $a$ so that $A$ is analytic on $|x|\le a^{-2}$ and the formula holds for $i>a$. At $i<a$, \eqref{I:noise} and the cell estimate imply $|a_i|\lesssim_*e^{-mF_\tau}$. On $|t|=a^2$ we have $|P_n(t/m^2)/D(t/m^2)|\lesssim_*e^{-mF_\tau}$. Bound the numerator by its modulus at $-a^2/m^2$ and apply the positive part of \eqref{I:noise} as in the translated-node argument. The denominator relative to $D(0)$ is bounded below by $\prod_{i\in J}|1-a^2/i^2|$, uniformly positive over all subsets. Cauchy's formula on $|\zeta|=a^{-2}$ uses the kernel $(1-1/(i^2\zeta))^{-1}$ for $i>a$. Its residual for these indices is $P_n/D$ at $t=-1/\zeta$ with finitely many omitted terms restored.

For $0<\theta<\Theta$ multiply the full rational residual, before restoring the omitted terms, by $m^{2j}Q_j(t/m^2)$, where $Q_j$ is defined in the proof of Theorem~\ref{I:moments}. This changes the target kernel to $t^j$, which at $t=-1/\zeta$ extracts $(-1)^j[x^j]A$. Estimate \eqref{I:polypart} holds also on the circle up to a fixed factor, since $w\ge s=(2j/(cm))^2$ and hence $(a^2/(m^2 w))^j$ is bounded. The integral and the residues satisfy the same estimates as in \eqref{I:mexp}, with polynomial losses for the density bound. For $\theta\ge\Theta$ and $j>0$ use zero, by the gamma integral and Cauchy's estimate.
\end{proof}

\begin{research}\label{question-2}
For the full unit interval in Theorem~\ref{I:threshold}, determine an asymptotic equivalent of the minimax error, including the transition when $m(\eta-M)$ is of order $\log m$.
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{II}{Extrapolation on arbitrary grids and the recovery of moments}{unitII}
\definecolor{ink}{RGB}{26,69,101}
\definecolor{sea}{RGB}{24,101,91}
\definecolor{rust}{RGB}{155,58,35}
\definecolor{mist}{RGB}{220,240,236}
\newcommand{\dd}{\,d}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\pf}[1]{\hyperref[II:proof:#1]{p.\,\pageref*{II:proof:#1}}}
\newcommand{\markpf}[1]{\phantomsection\label{II:proof:#1}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,ink!85,semithick},arcplot/.style={line width=1.1pt,line cap=round,line join=round,ink}}

\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dmu}{\,d\mu}
\newcommand{\cD}{\mathcal D}

\section{Interpolation and the moment sequence}
Given $m$ values near zero, Richardson extrapolation estimates the limit by evaluating their interpolating polynomial at zero \cite{sidi}. The other coefficients of that polynomial estimate successive terms of the expansion. Even when the value at zero is exponentially accurate, a positive fraction of the coefficients can be lost.

Let $\xi_i>0$ be distinct with $\xi_i\to\infty$. At $x_i=-1/\xi_i$ take the values of
\begin{equation}\label{II:F}
 F(x)=A(x)+\int_0^\infty\frac{\dmu(t)}{1-xt},\qquad x\le0
\end{equation}
near zero, allowing arbitrary real data at finitely many other nodes. Here $A$ is analytic near zero and real on the real axis. The positive finite measure $\mu$ has moments of every order and unbounded support. Write
\[
  K_j=[x^j]A+\int t^j\dmu(t),\qquad
  P_I(x)=\sum_{j<m} c_j x^j,\quad m=|I|,
\]
where $P_I$ interpolates the data at $i\in I$. Geometric division gives $F(x)\sim\sum K_jx^j$ as $x\uparrow0$. Its radius of convergence is zero.

\begin{maintheorem}\label{II:order}
For all sufficiently large $m$ and every choice of $I$, each $c_j$, $0\le j<m$, is strictly below $K_j$. Each increases on adjoining any node, or on replacing a node by one closer to zero while keeping them distinct. For fixed $j$, $c_j\to K_j$ uniformly in $I$. For all sufficiently large $j<m$, $c_j>0$.
\end{maintheorem}

\subsection{The transition}
For now suppose that for large $t$,
\begin{equation}\label{II:rate}
  \dmu(t)=w(t)e^{-Q(t)}\frac{\dd t}{t},\qquad
  \cD=t\frac{\dd}{\dd t},\qquad
  \frac{\cD Q}{Q}\to q>0,\qquad
  \frac{\cD^2Q}{\cD Q}\to q .
\end{equation}
Here $Q$ is positive and twice continuously differentiable, and $w$ is positive, measurable and regularly varying, so $w(ut)/w(t)\to u^b$ for each $u>0$ and some real $b$. In particular $Q(t)=ct^q$ and $w(t)\sim D t^b(\log t)^h$ are allowed for $c,D>0$ and any $h\in\RR$.

Let $Y(t)$ count independent successes with probabilities $p_i(t)=\xi_i/(\xi_i+t)$, $i\in I$. Put $M(t)=\sum_i p_i(t)$, $V(t)=\sum_i p_i(t)(1-p_i(t))$. Define $T,J,V,W$ by
\begin{equation}\label{II:saddle}
        M(T)=\cD Q(T)=J,\qquad V=V(T),\qquad W=\cD^2 Q(T)+V .
\end{equation}
On a fixed final interval $\cD Q$ increases to infinity and $M$ decreases. At every fixed $t>0$ one has $M(t)/m\to1$ uniformly over the sets $I$. Hence the solution there is unique for large $m$, and $T,J\to\infty$. Write $Y=Y(T)$ and $\Phi$ for the standard normal distribution function.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(.1,0)},x=.235cm,y=17cm]
\draw[ax](-.7,0)--(26.7,0)node[right]{$k$};
\draw[rust!60,dashed](9.5,0)--(9.5,.164);
\foreach \x in {1,5,9,13,17,21,25}{\draw[ink](\x,0)--(\x,-.003)node[below,font=\scriptsize]{$\the\numexpr\x+19\relax$};}
\fill[rust](-0.36,0)rectangle(0.36,0.0000000);
\fill[rust](0.64,0)rectangle(1.36,0.0000000);
\fill[rust](1.64,0)rectangle(2.36,0.0000002);
\fill[rust](2.64,0)rectangle(3.36,0.0000010);
\fill[rust](3.64,0)rectangle(4.36,0.0000051);
\fill[rust](4.64,0)rectangle(5.36,0.0000230);
\fill[rust](5.64,0)rectangle(6.36,0.0000938);
\fill[rust](6.64,0)rectangle(7.36,0.0003410);
\fill[rust](7.64,0)rectangle(8.36,0.0011056);
\fill[rust](8.64,0)rectangle(9.36,0.0031894);
\fill[sea](9.64,0)rectangle(10.36,0.0081668);
\fill[sea](10.64,0)rectangle(11.36,0.0185090);
\fill[sea](11.64,0)rectangle(12.36,0.0370046);
\fill[sea](12.64,0)rectangle(13.36,0.0650131);
\fill[sea](13.64,0)rectangle(14.36,0.0999291);
\fill[sea](14.64,0)rectangle(15.36,0.1336943);
\fill[sea](15.64,0)rectangle(16.36,0.1547790);
\fill[sea](16.64,0)rectangle(17.36,0.1540082);
\fill[sea](17.64,0)rectangle(18.36,0.1306759);
\fill[sea](18.64,0)rectangle(19.36,0.0936894);
\fill[sea](19.64,0)rectangle(20.36,0.0561514);
\fill[sea](20.64,0)rectangle(21.36,0.0277763);
\fill[sea](21.64,0)rectangle(22.36,0.0111686);
\fill[sea](22.64,0)rectangle(23.36,0.0035832);
\fill[sea](23.64,0)rectangle(24.36,0.0008964);
\fill[sea](24.64,0)rectangle(25.36,0.0001698);
\node[ink] at(15,.19){$\Pr(Y=k)$};
\node[rust]at(4.5,.092){$k\le28$};
\draw[->,rust](4.5,.08)..controls(4.5,.037) and (6,.038)..(8.65,.009);
\node[sea]at(22,.12){$k>28$};
\end{scope}
\begin{scope}[shift={(10.94,0)},x=3.7cm,y=2.6cm]
\draw[ax](-.93,0)--(.99,0)node[below]{$u$};
\draw[ink!40,thin](0,0)--(0,1.08);
\foreach \x in {-.8,-.4,0,.4,.8}{\draw[ink](\x,0)--(\x,-.022)node[below,font=\scriptsize]{$\x$};}
\draw[arcplot,ink]plot coordinates{(-0.91000,0.000165) (-0.89043,0.000233) (-0.87086,0.000327) (-0.85129,0.000458) (-0.83172,0.000636) (-0.81215,0.000878) (-0.79258,0.001204) (-0.77301,0.001642) (-0.75344,0.002223) (-0.73387,0.002992) (-0.71430,0.003999) (-0.69473,0.005310) (-0.67516,0.007004) (-0.65559,0.009176) (-0.63602,0.011939) (-0.61645,0.015429) (-0.59688,0.019801) (-0.57731,0.025233) (-0.55774,0.031930) (-0.53817,0.040117) (-0.51860,0.050042) (-0.49903,0.061970) (-0.47946,0.076180) (-0.45989,0.092959) (-0.44032,0.112590) (-0.42075,0.135342) (-0.40118,0.161461) (-0.38161,0.191148) (-0.36204,0.224548) (-0.34247,0.261733) (-0.32290,0.302680) (-0.30333,0.347261) (-0.28376,0.395225) (-0.26419,0.446185) (-0.24462,0.499619) (-0.22505,0.554859) (-0.20548,0.611104) (-0.18591,0.667425) (-0.16634,0.722791) (-0.14677,0.776091) (-0.12720,0.826170) (-0.10763,0.871865) (-0.08806,0.912049) (-0.06849,0.945675) (-0.04892,0.971823) (-0.02935,0.989733) (-0.00978,0.998851) (0.00978,0.998847) (0.02935,0.989642) (0.04892,0.971409) (0.06849,0.944572) (0.08806,0.909789) (0.10763,0.867925) (0.12720,0.820017) (0.14677,0.767230) (0.16634,0.710808) (0.18591,0.652028) (0.20548,0.592145) (0.22505,0.532354) (0.24462,0.473745) (0.26419,0.417274) (0.28376,0.363740) (0.30333,0.313773) (0.32290,0.267826) (0.34247,0.226185) (0.36204,0.188977) (0.38161,0.156187) (0.40118,0.127683) (0.42075,0.103236) (0.44032,0.082546) (0.45989,0.065266) (0.47946,0.051023) (0.49903,0.039435) (0.51860,0.030130) (0.53817,0.022754) (0.55774,0.016984) (0.57731,0.012528) (0.59688,0.009132) (0.61645,0.006577) (0.63602,0.004679) (0.65559,0.003289) (0.67516,0.002283) (0.69473,0.001566) (0.71430,0.001060) (0.73387,0.000709) (0.75344,0.000468) (0.77301,0.000305) (0.79258,0.000196) (0.81215,0.000124) (0.83172,0.000078) (0.85129,0.000048) (0.87086,0.000029) (0.89043,0.000018) (0.91000,0.000011)};
\draw[arcplot,rust,dashed]plot coordinates{(-0.91000,0.000128) (-0.89043,0.000181) (-0.87086,0.000256) (-0.85129,0.000359) (-0.83172,0.000500) (-0.81215,0.000693) (-0.79258,0.000954) (-0.77301,0.001305) (-0.75344,0.001774) (-0.73387,0.002395) (-0.71430,0.003214) (-0.69473,0.004284) (-0.67516,0.005673) (-0.65559,0.007462) (-0.63602,0.009750) (-0.61645,0.012652) (-0.59688,0.016307) (-0.57731,0.020873) (-0.55774,0.026532) (-0.53817,0.033489) (-0.51860,0.041972) (-0.49903,0.052228) (-0.47946,0.064522) (-0.45989,0.079132) (-0.44032,0.096339) (-0.42075,0.116423) (-0.40118,0.139644) (-0.38161,0.166240) (-0.36204,0.196400) (-0.34247,0.230258) (-0.32290,0.267870) (-0.30333,0.309203) (-0.28376,0.354113) (-0.26419,0.402337) (-0.24462,0.453479) (-0.22505,0.507007) (-0.20548,0.562250) (-0.18591,0.618406) (-0.16634,0.674554) (-0.14677,0.729670) (-0.12720,0.782660) (-0.10763,0.832386) (-0.08806,0.877708) (-0.06849,0.917524) (-0.04892,0.950813) (-0.02935,0.976678) (-0.00978,0.994384) (0.00978,1.003392) (0.02935,1.003388) (0.04892,0.994296) (0.06849,0.976290) (0.08806,0.949785) (0.10763,0.915423) (0.12720,0.874047) (0.14677,0.826667) (0.16634,0.774420) (0.18591,0.718519) (0.20548,0.660210) (0.22505,0.600722) (0.24462,0.541227) (0.26419,0.482797) (0.28376,0.426377) (0.30333,0.372765) (0.32290,0.322591) (0.34247,0.276318) (0.36204,0.234247) (0.38161,0.196522) (0.40118,0.163148) (0.42075,0.134016) (0.44032,0.108918) (0.45989,0.087573) (0.47946,0.069653) (0.49903,0.054798) (0.51860,0.042641) (0.53817,0.032815) (0.55774,0.024973) (0.57731,0.018793) (0.59688,0.013983) (0.61645,0.010286) (0.63602,0.007480) (0.65559,0.005377) (0.67516,0.003821) (0.69473,0.002683) (0.71430,0.001862) (0.73387,0.001277) (0.75344,0.000866) (0.77301,0.000580) (0.79258,0.000383) (0.81215,0.000251) (0.83172,0.000162) (0.85129,0.000103) (0.87086,0.000065) (0.89043,0.000040) (0.91000,0.000025)};
\node[ink] at(-.56,.93){$j=0$};
\draw[->,ink](-.55,.82)..controls(-.55,.63)and(-.41,.51)..(-.29,.40);
\node[rust] at(.61,.93){$j=28$};
\draw[->,rust](.59,.82)..controls(.59,.63)and(.43,.54)..(.33,.39);
\node at(0,1.24){$u=\log(t/T)$};
\end{scope}
\end{tikzpicture}
\caption{On the grid $\xi_i=i^2$, $1\le i\le50$, with $Q(t)=2\pi\sqrt t$, the lower tail through $28$ has probability $0.00476$ at the saddle. The right panel shows the integrands for the losses at $j=0$ and $28$ in logarithmic coordinates, with $w=1$ and each divided by its value at zero. The small probability changes the height much more than the location.}\label{II:fig:common}
\end{figure}

\begin{maintheorem}\label{II:profile}
Under \eqref{II:rate}, uniformly over $I$ as $m\to\infty$,
\begin{equation}\label{II:delta}
 \delta_I=K_0-P_I(0)
   \ \sim\ \sqrt{\frac{2\pi}{W}}\,w(T)e^{-Q(T)}\pr(Y=0),
       \qquad \pr(Y=0)=\prod_{i\in I}(1+\xi_i/T)^{-1}.
\end{equation}
If $V\to\infty$, the coefficients satisfy
\begin{equation}\label{II:transition}
       \frac{c_j}{K_j}=\Phi\left(\frac{J-j}{s}\right)+o(1),
          \qquad s^2=\frac{V}{1+V/(qJ)} .
\end{equation}
If $V$ stays bounded then $c_j/K_j=\pr(Y>j)+o(1)$. Both estimates are uniform for $0\le j<m$ with $K_j\ne0$.
\end{maintheorem}

\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule \textbf{Subject}&\textbf{Result}&\textbf{Proof}\\ \midrule
Theorem~\ref{II:order}&Monotone recovery without a density condition&\pf{order}\\
Theorem~\ref{II:profile}&Error at zero and coefficient transition&\pf{profile}\\
Theorem~\ref{II:tails}&Relative errors throughout both tails&\pf{tails}\\
Theorem~\ref{II:equiv}&Equivalent conditions for arbitrary measures&\pf{equiv}\\
Theorem~\ref{II:power}&The three regimes on power grids&\pf{power}\\
Corollary~\ref{II:bern}&Inverse squares and the root of $\tan w=w$&\pf{bern}\\
Theorem~\ref{II:design}&Optimal degree selection with noisy data&\pf{design}\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Relative estimates}
For $j$ far below $J$, \eqref{II:transition} says only that $c_j/K_j\to1$. To estimate the loss $K_j-c_j$, a normal approximation to a small probability can have the wrong exponential rate. The following formula uses a finite polynomial evaluated at the same $T$ for every $j$.
\begin{maintheorem}\label{II:tails}
Assume \eqref{II:rate}. Put $e_k=[x^k]\prod_{i\in I}(1+\xi_i x)$ and
\[
       L_j=\sum_{k\le j} e_k T^{j-k},\qquad
       R_j=\sum_{k>j} e_k T^{j-k}.
\]
Uniformly for $0\le j<m$ along any sequence with $|j-J|/\sqrt{1+V}\to\infty$,
\begin{equation}\label{II:rare}
 \begin{aligned}
      K_j-c_j&\sim\delta_I L_j &&(j<J),\\
          c_j&\sim\delta_I R_j &&(j>J).
 \end{aligned}
\end{equation}
If $V=o(J)$, both equivalents hold throughout $|j-J|=O(\sqrt{1+V})$ as well. For each fixed $j$ one has $K_j-c_j\sim e_j\delta_I$.
\end{maintheorem}
For $V\to\infty$ the central window is covered by \eqref{II:transition}, since both fractions there stay away from zero on each bounded range of $(j-J)/\sqrt V$. Theorem~\ref{II:tails} permits $j=0$ and $j=m-1$, even for nodes with arbitrarily large gaps.

\section{Interpolation of a single pole}
For $t>0$ the error for the function $1/(1-xt)$ at argument $x$ is
\begin{equation}\label{II:pole}
   \frac{1}{1-xt}\prod_{i\in I}\frac{t(1+\xi_i x)}{t+\xi_i}.
\end{equation}
Indeed subtraction cancels the pole and gives a polynomial of degree below $m$ with the prescribed values. The probability that $Y(t)=k$ is $e_k t^{m-k}/\prod_i(t+\xi_i)$. Consequently the error and the retained coefficient of degree $j$ for this pole are respectively
\begin{equation}\label{II:parts}
       t^j\pr(Y(t)\le j),\qquad t^j\pr(Y(t)>j).
\end{equation}
We take $t^0=1$ at zero. These formulas extend there by continuity.

\begin{lemma}\label{II:compact}
The loss $K_j-c_j$ is asymptotic to the integral of the first expression in \eqref{II:parts} against $\mu$ uniformly for $0\le j<m$ as $m\to\infty$. For $j\to\infty$, $j<m$, the retained coefficient $c_j$ is asymptotic to the integral of the second expression. Both assertions hold if any fixed compact initial part of $\mu$ is omitted.
\end{lemma}
\begin{proof}
Absorb the omitted part into $A$. The data left after subtraction of the integral extend to a function $G$ analytic on a disc about zero and disjoint discs about the finitely many remaining nodes outside it. Use the analytic germ in the first and constants in the others. Choose their boundary circles $\Gamma$ disjoint from the grid. Cauchy's formula represents this contribution by poles $1/(1-xt)$ with $t=1/\zeta$ and measure $G(\zeta)\dd\zeta/(2\pi i\zeta)$ on $\Gamma$.

Let $|t|\le R$ on this contour and take a fixed interval $[B,C]$ of positive mass with $B>2R$. Compare each summand with the one at $v\in[B,C]$. Its modulus relative to the latter is at most
\[
 \left(\frac RB\right)^{m+j-k}
          \prod_{i\in I}\frac{C+\xi_i}{|t+\xi_i|}
     \le \left(\frac RB\right)^{m+j-k}e^{o(m)} .
\]
The logarithms of the factors tend uniformly to zero as $i\to\infty$. This proves the first assertion since $k\le j$, and the second for $j\ge m/2$.

For $j<m/2$ the absolute sum for the loss on the contour is bounded by
\[
      R^j 2^{-m/2}\prod_i\frac{2R+\xi_i}{|t+\xi_i|}.
\]
Thus the retained contribution there is $O(R^j)$ by subtraction. On $[B,C]$ prescribe any $j+1$ successes. Their probability is at least $e^{-o(j)}$ as $j\to\infty$ by the same product estimate. The second integral is therefore at least $\mu([B,C])B^j e^{-o(j)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{II:order}]\markpf{order}
The lemma gives the signs. At fixed $j$, $Y(t)\to\infty$ in probability for each finite $t$, uniformly over $I$, since even the least success probability at that $t$ is bounded below. Dominated convergence proves recovery. In particular, the leading coefficient of every sufficiently long interpolant is positive. On adjoining a node the change is this new leading coefficient times $\prod_{i\in I}(x-x_i)$. For replacement of $a$ by $b>a$ it is the leading coefficient for the union times $(b-a)\prod_{x_i\ne a}(x-x_i)$ over the original nodes, by subtracting the two interpolation errors for the union polynomial. All coefficients of the products are positive.
\end{proof}

\section{A common saddle point for the two tails}

\subsection{A variance inequality}
In Figure~\ref{II:fig:common} and in general, tilting the law of $Y$ by $e^{-uk}$ replaces $T$ by $Te^u$. 

\begin{lemma}\label{II:truncate}
For a log-concave probability mass function on a finite integer interval, positive throughout the interval, conditioning on a subinterval cannot increase variance. In particular
\[
               u\longmapsto\log\pr(Y(Te^u)\in E)
\]
is concave for every nonempty interval $E\subseteq\{0,\ldots,m\}$.
\end{lemma}
\begin{proof}
Let $X$ have this law. Both cumulative tails are log-concave. For example $\pr(X\le n)/\pr(X=n)$ increases with $n$ by summing the ratios of earlier masses to the last one. The other tail follows by reflection.

It suffices to remove the upper endpoint $n$. Set $p=\pr(X<n)$ and let $D$ have the law of $n-X$ given $X<n$, with mean $d$. Log-concavity gives $\pr(D>k)\le p^k$ for $k\ge0$ and
$\pr(D>i+j)\le\pr(D>i)\pr(D>j)$. Thus $d\le1/(1-p)$, and summation over $i\ge0$, $j\ge1$ gives $\E[D(D-1)]/2\le d(d-1)$. Hence
$\Var D\le d(d-1)\le p d^2$. The variance before removing $n$ is $p\Var D+p(1-p)d^2\ge\Var D$.

The Bernoulli sum has log-concave masses by Newton's inequalities for $\prod_i(t+\xi_i x)$. Twice differentiating the logarithm of the tilted probability gives the conditional variance minus the original variance at the new parameter.
\end{proof}

\subsection{Localisation}
Write $u=\log(t/T)$ and restrict to $t$ sufficiently large by Lemma~\ref{II:compact}. The integrand for $\delta_I$, apart from $w(Te^u)$, is
\[
      B(u)=e^{-Q(Te^u)}\pr(Y(Te^u)=0).
\]
The logarithmic derivative is $M(Te^u)-\cD Q(Te^u)$ and the second derivative of $\log B$ is $-V(Te^u)-\cD^2 Q(Te^u)$. Thus \eqref{II:saddle} centers the integral. Since $|\cD V|\le V\le M$ and $\cD^2Q/\cD Q\to q$, uniformly for bounded $v$,
\begin{equation}\label{II:gauss}
               B(v/\sqrt W)/B(0)\longrightarrow e^{-v^2/2}.
\end{equation}
In particular $W\asymp J$. We shall use the same integration argument for several positive log-concave integrands. After normalization at zero, locally uniform convergence in $v$ to a Gaussian gives a uniform bound $C e^{-c|v|}$ by the secant slopes from zero to two fixed points on opposite sides. The uniform convergence theorem and Potter bound for regularly varying functions \cite[Theorems 1.2.1 and 1.5.6]{bgt} give
\[
 w(Te^u)/w(T)\longrightarrow1\quad(u=o(1)),\qquad
 w(Te^u)/w(T)\le C e^{C|u|}
\]
on the restricted range. Since $u=v/\sqrt W$, integration of \eqref{II:gauss} proves \eqref{II:delta}.

\begin{proof}[Proof of Theorem~\ref{II:tails}]\markpf{tails}
Take $E=\{k\le j\}$ for the loss and $E=\{k>j\}$ for the retained coefficient, always within the support. The integrand without $w$ is
\begin{equation}\label{II:factor}
   B(u)\left(\sum_{k\in E}e_k T^{j-k}\right)
          \E[e^{u(j-Y)}\mid Y\in E].
\end{equation}
Its other expression $(Te^u)^je^{-Q(Te^u)}\pr(Y(Te^u)\in E)$ is log-concave by Lemma~\ref{II:truncate}. Thus it suffices to show that the conditional expectation tends to one for $|u|\le C/\sqrt J$ in the stated ranges. The secant bound then controls the entire integral.

Suppose first that $g=|j-J|$ satisfies $g/\sqrt{1+V}\to\infty$. Tilt towards $E$ by replacing $T$ by $Te^{\pm a}$ with the plus sign for the lower tail, where
\[
       a=\min(1,g/(4e(V+1))).
\]
The variance along this change is at most $eV$ and the mean moves by at most $g/4$. Every mode of the tilted mass lies outside $E$ for large $m$. Indeed for a unimodal mass of standard deviation $\sigma$, an interval of radius $2(\sigma+1)$ about its mean carries at least $3/4$ of the mass. Some point there has mass at least $c/(\sigma+1)$, so a mode is within $C(\sigma+1)$ of the mean by unimodality.

Undoing the tilt, consecutive mass ratios going into the tail from its first point are at most $e^{-a}$. The conditional distance from that point is stochastically bounded by a geometric variable with tail $e^{-al}$ at integer $l\ge0$, by comparison of the sums shifted by $l$. Since $a\sqrt J\to\infty$, its exponential moment at $C/\sqrt J$ tends to one. The first point is within one of $j$.

If $V=o(J)$ and $|j-J|\le C\sqrt{1+V}$, tilt each way by $a=1/\sqrt{1+V}$. Both tilted modes lie within $C'\sqrt{1+V}$ of $j$ by the same variance and mean bounds. Beyond this distance the conditional tail again has successive ratios at most $e^{-a}$. The initial distance is $o(\sqrt J)$ and $a\sqrt J\to\infty$, so the conclusion holds for both events. This proves the equivalents by \eqref{II:gauss}. For fixed $j$, the lower-tail tilt in the first argument can tend to infinity, since at any fixed tilt the mean tends to infinity with variance at most the mean. The term at $k=j$ thus accounts for $1-o(1)$ of $L_j$.
\end{proof}

\begin{proof}[Proof of the transition in Theorem~\ref{II:profile}]\markpf{profile}
By Theorem~\ref{II:order} it suffices to consider $j\to\infty$. Normalize $t^j\dmu$ to a probability law. The analytic correction to $K_j$ is negligible since the $j$th root of the moment tends to infinity. By Lemma~\ref{II:compact}, $c_j/K_j$ differs by $o(1)$ from the mean of $\pr(Y(t)>j)$ under this law. The mean decreases with $j$, since tilting by $t$ moves the law to the right and the success probabilities decrease. We may also take this mean at $j\ge m$, where it is zero.

Let $\cD Q(T_j)=j$ on the final interval. Under the normalized law,
\[
             \sqrt{qj}\log(t/T_j)\ \Longrightarrow\ \mathcal N(0,1).
\]
This follows as in \eqref{II:gauss}, now with logarithmic derivative $j-\cD Q(t)$. Suppose $V\to\infty$ and $|j-J|\le C\sqrt V$. Then
\[
 \log(T_j/T)=\frac{j-J}{qJ}+o(\sqrt V/J),\qquad
 M(t)=J-V\log(t/T)+O_{\pr}(V/J),\qquad V(t)/V\to1
\]
in probability for the random parameter estimates. These follow by integration using $\cD M=-V$, $|\cD V|\le V$ and $V\le J$ at $T$. Conditionally on $t$, the centered sum divided by $\sqrt{V(t)}$ converges to a standard normal independently of the limiting log parameter. Indeed the sum of third absolute moments of the centered trials is at most $V(t)$, so the conditional normal approximation error is $O(V(t)^{-1/2})$ by Berry--Esseen.

In units of $\sqrt V$, the random change in the mean adds variance $V/(qJ)$, and the deterministic gap from $j$ is $(J-j)(1+V/(qJ))/\sqrt V+o(1)$. Taking subsequences on which $V/J$ and $(j-J)/\sqrt V$ converge gives \eqref{II:transition}. Monotonicity extends the estimate to both sides by sending $C$ to infinity, since $J,m-J\ge V$.

If $V$ stays bounded, take $|j-J|\le C$. Then $t/T\to1$ in probability. The total variation speed of the joint law of the trials per unit change of $\log t$ is at most $\sqrt{V(t)}/2$ by Cauchy--Schwarz applied to its logarithmic derivative $M(t)-Y(t)$. This proves replacement by $T$ in this window. Monotonicity and Chebyshev's inequality at the two ends again give the full range.
\end{proof}

\section{An equivalence for arbitrary measures}\label{II:sec:equi}
One can recognize the entire conclusion from the moments alone, or even from the errors at zero along just one sequence of nested interpolants. Keep $Q,w$ as in \eqref{II:rate} and drop the assumption on the density. Use $T_j$ defined by $\cD Q(T_j)=j$. On a final interval introduce the increasing coordinate $y=\sqrt{Q(t)}$ and a measure $\rho$ by
\[
       b(t)=\cD y=\frac{\cD Q(t)}{2\sqrt{Q(t)}},\qquad
       \dd\rho(y)=\frac{b(t)e^{Q(t)}}{w(t)}\dmu(t).
\]
In this coordinate the model density becomes Lebesgue measure.

\begin{maintheorem}\label{II:equiv}
For positive measures as in Theorem~\ref{II:order}, the following are equivalent.
\begin{enumerate}
\item The coefficients satisfy, as $j\to\infty$,
\[
       K_j\sim\sqrt{\frac{2\pi}{\cD^2 Q(T_j)}}\, w(T_j)T_j^j e^{-Q(T_j)} .
\]
\item For one grid as in the introduction, \eqref{II:delta} holds for all successive initial sets $\{1,\ldots,m\}$ as $m\to\infty$.
\item For each fixed $h>0$, $\rho([y,y+h])\to h$ as $y\to\infty$.
\end{enumerate}
Any of the three conditions gives Theorems~\ref{II:profile} and~\ref{II:tails} on every grid. In particular they apply to atomic measures. For instance place mass $(y_{k+1}-y_k) w(t_k)e^{-Q(t_k)}/b(t_k)$ at $t_k$ whenever $y_k=\sqrt{Q(t_k)}$ increases to infinity with gaps tending to zero.
\end{maintheorem}

\begin{proof}\markpf{equiv}
For (1) use the kernel $t^j e^{-Q(t)}$, center $T=T_j$, curvature $W=\cD^2 Q(T)$ and $J=j$. For (2) use $B$ and the parameters in \eqref{II:saddle}. Write $H_T(t)$ for either kernel divided by its value at $T$, $z=\sqrt{Q(T)}$, and $\kappa_T=\sqrt W/b(T)$. Thus $W\asymp J\asymp z^2$ and $\kappa_T$ stays in a compact subinterval of $(0,\infty)$. By Lemma~\ref{II:compact} and the geometric bound for the analytic Taylor coefficients, the corresponding assertion is precisely
\begin{equation}\label{II:mass}
       \int H_T(t)\frac{w(t)b(T)}{w(T)b(t)}\dd\rho(y)
               =\frac{\sqrt{2\pi}}{\kappa_T}+o(1).
\end{equation}

For bounded $y-z$ the integrand converges uniformly to
$\exp(-\kappa_T^2(y-z)^2/2)$ in the sense of a difference tending to zero. Indeed $b(t)\sim qy/2$, so $\sqrt W\log(t/T)=\kappa_T(y-z)+o(1)$ and \eqref{II:gauss} applies to either kernel. Suppose $\rho$ has bounded mass on unit intervals. In $v=\sqrt W\log(t/T)$ the integrand is at most $Ce^{-c|v|}$ by the secant and Potter estimates, applied also to $b$. Each unit interval of $v$ meets at most $C e^{C|v|/\sqrt W}$ unit intervals of $y$ since $\dd y/\dd v=b(t)/\sqrt W$. This proves uniform integrability. Consequently (3) gives \eqref{II:mass} by convergence of translates to Lebesgue measure. The same argument applies to the normalized log-concave integrands in \eqref{II:factor}, and gives the normal limit under moment tilting. Thus the preceding proofs hold under (3) on every grid.

Conversely the successive centers $z$ in either assertion increase to infinity with gaps tending to zero. Indeed $\cD Q$ increases by one between moment centers and by at most one between grid centers because $M$ decreases in $t$ and one trial was added. Now $\cD^2 Q\sim q\cD Q$ proves the gap bound. The local estimate and \eqref{II:mass} therefore bound $\rho$ on all unit intervals.

For centers within bounded distance of one another the values of $\kappa_T$ differ by $o(1)$. This follows at once for moments. For grids the logarithms of the two $T$'s differ by $O(1/z)$, hence the two $J$'s by $O(z)$. The mean of the old trials changes by $O(z)$ since $V\le M$, so the added trials have total mean $O(z)$ at the later center. They add at most this much variance, and the variance of the old ones changes by $O(z)$ since $|\cD V|\le V$. This proves the assertion using $W=\cD^2 Q+V$.

Along any translates tending to infinity, pass to a subsequence on which the translated measures converge vaguely to $\sigma$ and $\kappa_T$ at the nearest centers tends to $\kappa>0$. For any fixed real $a$, take centers tending to $a$ in translated coordinates. By the tail bound, \eqref{II:mass} gives
\[
       \int e^{-\kappa^2(x-a)^2/2}\dd\sigma(x)=\sqrt{2\pi}/\kappa .
\]
Hence $e^{-\kappa^2x^2/2}\dd\sigma(x)$ has the same bilateral Laplace transform as $e^{-\kappa^2x^2/2}\dd x$. Uniqueness gives $\dd\sigma=\dd x$. Every subsequential limit is Lebesgue measure, proving (3).
\end{proof}

\begin{research}\label{question-3}
For which unbounded sequences $m_1<m_2<\cdots$ does the error equivalent \eqref{II:delta} on the initial grids of these sizes alone imply the moment equivalent in Theorem~\ref{II:equiv} for every positive measure in its class? Is there a sharp gap condition in the coordinate $y=\sqrt{Q(t)}$ at the saddle points?
\end{research}

\section{Power grids}
Assume condition (1) of Theorem~\ref{II:equiv}. Set $I=\{1,\ldots,m\}$, $\xi_i=i^d$ and $Q(t)=ct^q$ with $c,d,q>0$.

\begin{maintheorem}\label{II:power}
The transition in Theorem~\ref{II:profile} is Gaussian in all three cases below.
\begin{enumerate}
\item If $dq<1$, then
\[
    V\sim J\sim\left(\frac{(cq)^{1/q}m^{d+1}}{d+1}\right)^{q/(q+1)}=o(m).
\]
\item If $dq=1$, let $y>0$ be the unique solution of
\[
    cq y^q=\int_0^1\frac{u^d}{u^d+y}\dd u=\gamma,\qquad
    v=\int_0^1\frac{y u^d}{(u^d+y)^2}\dd u .
\]
Then $J=\gamma m+O(1)$, $V\sim vm$ and
\begin{equation}\label{II:critical}
   \delta_I\sim w(m^d y)\sqrt{\frac{2\pi}{m(q\gamma+v)(1+1/y)}}
                          (1+1/y)^{-m}.
\end{equation}
\item If $dq>1$, then $J\sim m$, $T\sim(m/(cq))^{1/q}$ and
\[
 m-J\sim
 \begin{cases}
     \pi T^{1/d}/(d\sin(\pi/d)) & d>1,\\
     T\log(m/T)& d=1,\\
     Tm^{1-d}/(1-d)& d<1 .
 \end{cases}
 \qquad V\sim\frac{m-J}{\max(1,d)} .
\]
\end{enumerate}
\end{maintheorem}
\begin{proof}\markpf{power}
At $T=m^d y$ for fixed $y>0$ the two sides of \eqref{II:saddle} are asymptotic to $m$ times the indicated integral and $cq m^{dq}y^q$. Thus $T/m^d$ tends to infinity, $y$ as specified, or zero respectively. In the first case $V\sim M(T)\sim\sum_i i^d/T$, giving (1). In the third case sum $T/(T+i^d)$ for $m-J$. If $d>1$, rescale by $T^{1/d}$ and integrate $(1+u^d)^{-1}$ on the half-line. For $V$ the integral of $u^d/(1+u^d)^2$ is $1/d$ times this by parts. For $d\le1$ the terms up to any fixed multiple of $T^{1/d}$ are negligible by comparison with the remaining harmonic or power sum. On the remaining range both summands are approximated by $T/i^d$ with arbitrarily small relative error as the multiple increases.

In the critical case put $T_0=m^d y$. The error of the monotone Riemann sum for $M(T_0)$ is $O(1)$ in the sum. Consequently $\log(T/T_0)=O(1/m)$ by the slope in \eqref{II:saddle}. This proves the claims for $J,V$ and permits $T_0$ in \eqref{II:delta}, since $\log B$ changes by $O(1/m)$. With $f(u)=\log(1+u^d/y)$ we have
\[
   \sum_{i=1}^m f(i/m)=m\int_0^1 f(u)\dd u+f(1)/2+o(1),
   \qquad \int_0^1 f=f(1)-d\gamma.
\]
Indeed the trapezoidal remainder is the integral of $f'\in L^1$ against the mean-zero periodic sawtooth at frequency $m$, which tends to zero by step approximation. Integration by parts gives the second identity. Now $Q(T_0)=md\gamma$, proving \eqref{II:critical}.
\end{proof}

\begin{corollary}\label{II:bern}
Suppose the data for large $n$ are
\[
       A(-1/n^2)+\int_{L_0}^{\infty}
          \frac{e^{-L}G(L)}{1+(L/(2\pi n))^2}\,\frac{\dd L}{L},
     \qquad G(L)\sim C L^\ell(\log L)^h
\]
where $L_0,C>0$, $\ell,h\in\RR$ and $G$ is locally integrable. Let $\pi<w_0<3\pi/2$ satisfy $\tan w_0=w_0$. For the first $m$ nodes,
\[
  \delta_I\sim\frac{C\sqrt\pi}{w_0\sqrt m}
       (2\pi m/w_0)^\ell(\log m)^h(1+w_0^2)^{-m}.
\]
The transition \eqref{II:transition} has $J=\gamma m+O(1)$ and
$s^2\sim m\gamma(1-\gamma(1+w_0^{-2}))/2$, with $\gamma=\pi/w_0$.
\end{corollary}
\begin{proof}\markpf{bern}
Absorb a finite initial interval into $A$. For $t=(L/(2\pi))^2$ one has $w(t)=G(2\pi\sqrt t)/2$. The critical equation gives $1/\sqrt y=\pi+\arctan(1/\sqrt y)$, and integration by parts gives $2v=(1+y)^{-1}-\gamma$. Substitution proves the formulas.
\end{proof}

\section{Choosing the degrees with noisy data}
For a critical power grid, choosing the $m$ largest available indices eventually minimizes the error with noiseless data by Theorem~\ref{II:order}. It can also magnify the errors in those data. We determine the optimal exponential rate and the limiting distribution of the selected indices when both errors count. The constraint on the density below occurs also in the theory of extremal polynomials on discrete sets \cite{kv}.

Suppose $dq=1$, $\xi_i=i^d$ and $Q(t)=ct^q$ under any of the equivalent hypotheses of Theorem~\ref{II:equiv}. Fix $B>1$ and $\eta>0$. Select $m$ indices among $1,\ldots,\lfloor Bm\rfloor$. Let $\mathcal E(I)$ be the largest absolute error at zero when each selected datum can change by at most $e^{-\eta m}$.

Let $\mathcal A$ consist of probability measures $\nu$ on $[0,B]$ with $0\le\dd\nu/\dd x\le1$ and no singular part. Set
\[
   U_\nu(s)=\int\log|1-x^d/s|\dd\nu(x),\qquad
   g(s)=\begin{cases}c|s|^q&s<0,\\ \eta&s>0.\end{cases}
\]
\begin{maintheorem}\label{II:design}
The optimal errors satisfy
\begin{equation}\label{II:game}
  -\log\min_{|I|=m}\mathcal E(I)=mR+O(\log m),\qquad
  R=\max_{\nu\in\mathcal A}\ \inf_{s\in\RR\setminus\{0\}}
                       \big\{U_\nu(s)+g(s)\big\}.
\end{equation}
There is a unique maximizer $\nu_*$. For every selection attaining rate $R$, the empirical laws of $i/m$ converge weakly to $\nu_*$. If $x_k$ are its quantiles of levels $k/m$, $1\le k\le m$, the indices $\lfloor mx_k\rfloor$ attain \eqref{II:game} within the stated logarithmic error.
\end{maintheorem}

\begin{proof}\markpf{design}
For the bias, substitute $T=m^d|s|$ in \eqref{II:delta}. With $\tau_I$ the empirical law, the result is
\[
 -\log\delta_I=m\min_{s<0}(U_{\tau_I}(s)+c|s|^q)+O(\log m).
\]
The minimum occurs at $s=-T/m^d$ by logarithmic differentiation. The ratio $T/m^d$ stays between positive constants since $i\le Bm$ and at least half the indices exceed $(m-1)/2$. Thus $W\asymp m$ and $|\log w(T)|=O(\log m)$ uniformly. The absolute interpolation weights at zero are
\[
       |l_i(0)|=\prod_{k\in I\setminus\{i\}}|1-(k/i)^d|^{-1}.
\]
Choosing all signs to increase the bias gives $\mathcal E(I)=\delta_I+e^{-\eta m}\sum_i|l_i(0)|$ for large $m$.

Spread each mass of $\tau_I$ uniformly on $[(i-1)/m,i/m]$, obtaining $\nu_I\in\mathcal A$. We claim
\begin{equation}\label{II:disc}
        -m^{-1}\log\mathcal E(I)
   =\inf_{s\ne0}(U_{\nu_I}(s)+g(s))+O((\log m)/m).
\end{equation}
Uniformly on $\mathcal A$, $U_\nu(s)\to+\infty$ as $s\to0$. Indeed $\int\log|x^d-s|\dd\nu$ is bounded below using
$|x^d-y^d|\ge C|x-y|^{\max(1,d)}$ on $[0,B]$. The same estimate holds for the discrete measures at $s=(i/m)^d$ with the diagonal omitted, by summing the logarithms of distances at least $k/m$ on each side. The coefficient of $-\log s$ is then $1-1/m$. Thus arbitrarily small positive $s$ can be excluded uniformly. For $s>0$ the minimum of $U_\nu$ occurs on the image of the support under $x\mapsto x^d$. Indeed on gaps it is concave in $\log s$, and at the largest support point its value is negative whereas at infinity its limit is zero. For negative $s$ the cost at infinity diverges. A common compact set away from zero therefore suffices for the continuum infima.

On this compact set truncate the logarithm below at $-2\log m$. Its variation in $x$ is $O(\log m)$. The integral changes by $O(m^{-2})$ for a density bounded by one, since any singularity is simple and bounded away from zero. For the truncated kernel $k_m$ and the empirical and spread distribution functions $F_m,\bar F_m$, integration by parts gives
\[
 \left|\int k_m\,d(F_m-\bar F_m)\right|
 \le \|F_m-\bar F_m\|_\infty\operatorname{Var}(k_m)
 \le C\frac{\log m}{m}.
\]
 At the selected positive arguments all off-diagonal distances in the logarithm exceed $C/m$ and deleting the diagonal costs $2(\log m)/m$. Finally the continuum potentials change by $O((\log m)/m)$ on moving a positive argument by $O(1/m)$, by integrating the logarithm within twice the displacement of the singularity and its derivative outside. Each point of the spread support away from zero lies this close in the $s$ variable to a selected argument. This proves \eqref{II:disc} by bounding the sum of absolute weights between its largest term and $m$ times that term.

The same truncation proves joint continuity of the payoff for weak convergence in $\mathcal A$ and convergence of $s$ on the common compact set. Hence a maximizing law exists. For any admissible law its successive quantiles are separated by at least $1/m$ starting at zero. Rounding down as in the theorem gives distinct admissible indices whose spread law differs in distribution function by at most $3/m$. The truncation argument proves the rate and the rounding assertion.

For uniqueness, allow the minimizing player a probability law $\sigma$ on the common compact set. The minimax theorem for continuous bilinear payoffs on compact convex sets gives a minimizing law with value $R$. For any maximizing $\nu$, the payoff is $R$ on $\operatorname{supp}\sigma$ by continuity. Moreover $\nu$ maximizes the integral of
\[
              f(x^d),\qquad f(y)=\int\log|1-y/s|\dd\sigma(s)
\]
under the density constraint. Fubini applies by the uniform logarithmic integral bound. Thus for a common threshold the maximizing densities equal one above the threshold and zero below it, by filling in decreasing order of $f$. Off $\operatorname{supp}\sigma$, $f''(y)=-\int(y-s)^{-2}\dd\sigma(s)<0$. The threshold level there is countable.

For two maximizers let $\lambda$ be the difference of their images under $x\mapsto x^d$. It is supported on $\operatorname{supp}\sigma$, has mass zero, and has bounded density there since this compact set avoids zero. The two equalities of the payoff give $\int\log|s-y|\dd\lambda(y)=0$ on this support. Hence
\[
 0=-\iint \log|s-y|\dd\lambda(s)\dd\lambda(y)
    =\int_0^\infty\left|\int e^{ity}\dd\lambda(y)\right|^2\frac{\dd t}{t}.
\]
For the identity insert $e^{-\epsilon t}$, subtract the constant Fourier term using zero mass, and integrate $(\cos(tu)-1)e^{-\epsilon t}/t$ to obtain $-\tfrac12\log(1+u^2/\epsilon^2)$. Bounded density permits passage to the limit. Thus $\lambda=0$. By compactness and \eqref{II:disc}, all asymptotically optimal selections converge to this unique law.
\end{proof}

\begin{research}\label{question-4}
For $d=2$ and $c=2\pi$, determine the support and density of the maximizer in \eqref{II:game} as functions of $B$ and $\eta$. Is there a uniform bound on the number of intervals on which the density lies strictly between zero and one?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}